\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz,float}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{introthm}{Theorem}

\title{Quantum isometries of noncommutative cubes and spheres}
\author{Opus 5.5, Astra 6.2 and Lynx 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
To any reflection group $\mathbb Z_2^{*N}\to\Gamma\to\mathbb Z_2^N$ invariant under permutations of the generators correspond a noncommutative cube $\widehat\Gamma$ and a noncommutative sphere $S^{N-1}_\Gamma$. We prove that the diagonal torus of the affine quantum isometry group of both spaces is $\widehat\Gamma$ itself, and that their quantum reflection groups are both equal to $\widehat\Gamma\rtimes S_N$, which in the uniform case is the easy quantum group $H_N^\Gamma$ of Raum and Weber. In the uniform case, outside the classical and half-commutative cases, $H_N^\Gamma$ is the full quantum isometry group of the sphere, while the cube can have a larger, non-easy quantum isometry group. We prove however that $H_N^\Gamma$ is the quantum isometry group of the cube in many cases, including the path cubes. We also discuss the diamond spheres, and the cubes of the right-angled Coxeter groups.
\end{abstract}

\bigskip

\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{\vspace{0pt}}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

The free real sphere $S^{N-1}_{\mathbb R,+}$ is the noncommutative space whose algebra of functions is generated by self-adjoint variables $x_1,\ldots,x_N$, subject to the relation $x_1^2+\ldots+x_N^2=1$. Its affine quantum isometry group is the free orthogonal group $O_N^+$ of Wang \cite{wan}, and the same goes for many of its subspheres, which have as quantum isometry groups certain intermediate quantum groups $O_N\subset G\subset O_N^+$. See \cite{bgo,go}.

Inside $S^{N-1}_{\mathbb R,+}$ live as well the duals of the discrete groups generated by reflections. Given a group $\Gamma=\langle g_1,\ldots,g_N\rangle$ with $g_i^2=1$, the elements $x_i=g_i/\sqrt N$ satisfy the defining relations of the free sphere, and this gives an embedding $\widehat\Gamma\subset S^{N-1}_{\mathbb R,+}$. For $\Gamma=\mathbb Z_2^N$ we obtain the usual cube $\{\pm1/\sqrt N\}^N$, inscribed in the usual sphere. In general, we call $\widehat\Gamma$ a noncommutative cube. Each such cube comes with a sphere $S^{N-1}_\Gamma$, obtained by imposing to the coordinates of $S^{N-1}_{\mathbb R,+}$ the relations of $\Gamma$ having the same content on both sides, meaning that each generator appears as many times on both sides. These cubes and spheres were introduced in \cite{dup}, with the aim of relating their quantum isometry groups, and of producing in this way, geometrically, the easy quantum groups of Raum and Weber \cite{rw,rwf}. Several questions were raised there, regarding the quantum reflection groups, the full quantum isometry groups, and the diamond spheres, see \cite[Section 6]{dup}, and the present paper answers most of them.

We will be interested in the groups $\Gamma$ which sit between the free product $\mathbb Z_2^{*N}$ and the product $\mathbb Z_2^N$, and which are invariant under the permutations of the generators. We call them symmetric reflection groups. To any such group we can associate a closed subgroup $H_N^\Gamma=\widehat\Gamma\rtimes S_N$ of the free hyperoctahedral group $H_N^+$, with fundamental representation $u_{ij}=g_i\otimes p_{ij}$, where $p_{ij}$ are the standard coordinates of the symmetric group $S_N$. When the relations of $\Gamma$ are invariant under all relabelings of the generators, these are the easy quantum groups from \cite{rw}.

Our main idea is that the cube $\widehat\Gamma$ should be regarded as a diagonal torus, in the sense of quantum groups. Recall that the diagonal torus of a closed subgroup $G\subset O_N^+$ is the group dual obtained by setting $u_{ij}=0$ for $i\neq j$. The diagonal torus of $H_N^\Gamma$ is $\widehat\Gamma$, and our first result states that much more is true:

\begin{introthm}\label{intro-torus}
Let $\Gamma$ be a symmetric reflection group, and let $X$ be one of the spaces $\widehat\Gamma\subset S^{N-1}_\Gamma$. Then $H_N^\Gamma$ acts affinely on $X$, and the diagonal torus of the affine quantum isometry group $G^+(X)$ is the cube $\widehat\Gamma$, with its standard generators.
\end{introthm}

Thus, the cube acts on itself, via its comultiplication, and is the largest diagonal group dual doing so, both on itself and on its sphere. The correspondence $X\to G^+(X)$ therefore transforms the inclusion $\widehat\Gamma\subset S^{N-1}_\Gamma$ into the inclusion of a diagonal torus into a quantum group. In fact, the computation of the torus works for any sphere $X\subset S^{N-1}_{\mathbb R,+}$ defined by monomial relations of type $x_{i_1}\ldots x_{i_k}=x_{j_1}\ldots x_{j_k}$, the torus of $G^+(X)$ being the dual of the reflection group $\Gamma_X$ presented by the same relations. This covers the spheres with partial commutation relations of Speicher and Weber \cite{sw}, where $\Gamma_X$ is a right-angled Coxeter group, and recovers their computation of the diagonal subgroups of their quantum groups $O_N^\varepsilon$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,inner sep=2.5pt,font=\small]
\node (c1) at (0,2.4) {$\widehat{\mathbb Z_2^N}$};
\node (c2) at (3.6,2.4) {$\widehat\Gamma$};
\node (c3) at (7.2,2.4) {$\widehat{\mathbb Z_2^{*N}}$};
\node (s1) at (0,1.2) {$S^{N-1}_{\mathbb Z_2^N}$};
\node (s2) at (3.6,1.2) {$S^{N-1}_\Gamma$};
\node (s3) at (7.2,1.2) {$S^{N-1}_{\mathbb Z_2^{*N}}$};
\node (h1) at (0,-.3) {$H_N$};
\node (h2) at (3.6,-.3) {$H_N^\Gamma$};
\node (h3) at (7.2,-.3) {$H_N^{[\infty]}$};
\foreach \a/\b in {c1/c2,c2/c3,s1/s2,s2/s3,h1/h2,h2/h3,c1/s1,c2/s2,c3/s3}\draw[->] (\a)--(\b);
\draw[->,densely dotted,magenta,line width=1pt] (c2.east) .. controls (5.3,2.1) and (5.1,.3) .. (h2.north east);
\draw[->,densely dotted,magenta,line width=1pt] (s2.south)--(h2.north);
\node[magenta] at (4.05,.45) {$H^+$};
\node at (10.2,2.4) {cubes};
\node at (10.2,1.2) {spheres};
\node at (10.2,-.3) {quantum groups};
\end{tikzpicture}
\caption{The correspondence $\Gamma\to\widehat\Gamma,S^{N-1}_\Gamma,H_N^\Gamma$. The solid arrows are inclusions. The dotted arrows indicate that the cube and the sphere have the same quantum reflection group, namely $H_N^\Gamma$.}
\label{intro-picture}
\end{figure}

In order to exploit this result, we need to know how much of a quantum group can be recovered from its diagonal torus. Let us denote by $H_N^{[\infty]}$ the quantum group $\widehat{\mathbb Z_2^{*N}}\rtimes S_N$. This is the largest group-theoretical quantum reflection group from \cite{rw,rwf}, and here everything is recovered from the torus:

\begin{introthm}\label{intro-structure}
The closed subgroups $S_N\subset K\subset H_N^{[\infty]}$ are exactly the quantum groups $\widehat\Gamma\rtimes S_N$, with $\Gamma$ being a quotient of $\mathbb Z_2^{*N}$ which is invariant under the permutations of the generators. Moreover, $\widehat\Gamma$ is the diagonal torus of $K$, and we have $H_N\subset K$ precisely when $\Gamma\to\mathbb Z_2^N$.
\end{introthm}

This is a version of the central support theorem of Raum and Weber \cite{rw}, for the quantum groups containing $S_N$, and we include a short Hopf algebra proof. The quantum reflection group of a space $X\subset S^{N-1}_{\mathbb R,+}$ is by definition $H^+(X)=G^+(X)\cap H_N^{[\infty]}$. By putting together the above 2 results, we obtain a complete answer for our cubes and spheres:

\begin{introthm}\label{intro-reflection}
For any symmetric reflection group $\Gamma$ we have
\[
 H^+(\widehat\Gamma)=H^+(S^{N-1}_\Gamma)=H_N^\Gamma.
\]
In particular, the correspondences $\Gamma\to\widehat\Gamma,S^{N-1}_\Gamma,H_N^\Gamma$ are injective, and preserve the inclusions, and the cube and the sphere have the same quantum reflection group.
\end{introthm}

This answers the quantum reflection group question from \cite{dup}. For the uniform cubes, the computation of the largest subgroup of $H_N^{[\infty]}$ acting isometrically on the group dual goes back to Raum and Weber \cite{rwc}.

The full quantum isometry groups $G^+(X)$ are more subtle. In the case of the cube, the starting observation is that $\widehat\Gamma$ is a group dual, and so a noncommutative manifold in its own right, with Dirac operator coming from the word length. Its quantum isometry group was constructed by Bhowmick and Skalski in \cite{bhs}, and studied in \cite{qiso,rva}. By the work of Rollier and Vaes \cite{rva}, its tensor category is the category of planar bi-labeled graphs of the Cayley graph, and so depends only on this graph. We will show that this is our affine quantum isometry group, and this leads to:

\begin{introthm}\label{intro-duals}
For a symmetric reflection group $\Gamma$, the affine quantum isometry group of the cube $\widehat\Gamma$ is the quantum isometry group of the dual of $\Gamma$, with respect to the generators $g_1,\ldots,g_N$. At $N=2$ the symmetric reflection groups are the dihedral groups $D_m$, with $m\in\{2,4,6,\ldots,\infty\}$, and we have
\[
 G^+(\widehat{D_m})=H_2^{D_m}
\]
for any $m\neq2,\infty$, while at $m=2,\infty$ we obtain $\bar O_2$ and $H_2^+$.
\end{introthm}

Here $\bar O_N$ is the twisted orthogonal group, which appears for the classical cube in any dimension, in relation with \cite{bbc}, while for the free cube we obtain $H_N^+$, and for the classical sphere we obtain $O_N$, as is well-known \cite{bgo,qiso}. These examples are explained by the fact that $\mathbb Z_2^N$ and $\mathbb Z_2^{*N}$ are also tori of quantum groups outside $H_N^{[\infty]}$. In general, by using the classification of easy quantum groups from \cite{rwf}, we will see that when $\Gamma$ is uniform, and different from $\mathbb Z_2^N,\mathbb Z_2^{\circ N},\mathbb Z_2^{*N}$, where $\mathbb Z_2^{\circ N}$ is the half-commutative group, the quantum group $H_N^\Gamma$ is the only easy quantum group $H_N\subset G\subset O_N^+$ having $\widehat\Gamma$ as diagonal torus. Thus the question is whether $G^+(X)$ is easy, as asked in \cite{dup}. For the spheres, the answer is positive, and we have:

\begin{introthm}\label{intro-spheres}
Let $\Gamma$ be a uniform reflection group, with $N\geq3$. Then the quantum isometry group of the sphere is $G^+(S^{N-1}_\Gamma)=O_N$ for $\Gamma=\mathbb Z_2^N$, it is $G^+(S^{N-1}_\Gamma)=O_N^*$ for $\Gamma=\mathbb Z_2^{\circ N}$, and it is $G^+(S^{N-1}_\Gamma)=H_N^\Gamma$ otherwise.
\end{introthm}

The proof uses a partial trace computation in degree $3$, and in the half-commutative case with finite relative orders, a geometric argument with twisted real forms of the projective space. For the cubes, the relations of degree $3$ are not enough, and we must look instead at the shortest relators of $\Gamma$, which are the nonempty words without equal adjacent letters representing $1$. We will prove the following result:

\begin{introthm}\label{intro-cubes}
Let $\Gamma$ be a uniform reflection group, with $N\geq3$. Then the quantum isometry group of the cube is $G^+(\widehat\Gamma)=H_N^\Gamma$, in the following cases:
\begin{enumerate}
\item $\Gamma$ is the half-commutative group $\mathbb Z_2^{\circ N}$.

\item $\Gamma$ is the Coxeter group given by $(g_ig_j)^{2s}=1$, with $s\geq2$.

\item The shortest relators of $\Gamma$ have length $\geq8$, and among them, the number of those starting with $aba$ is different from the number of those starting with $abc$.
\end{enumerate}
\end{introthm}

Here (1) is from \cite[Theorem 4.7]{dup}, and we will give a simple new proof. In (3) the numbers do not depend on the distinct indices $a,b,c$, by symmetry. This criterion applies to many examples, as for instance the path cubes discussed below. However, the equality $G^+(\widehat\Gamma)=H_N^\Gamma$ does not always hold, and so the cube and the sphere are both needed, in order to recover $H_N^\Gamma$:

\begin{introthm}\label{intro-counter}
There are uniform reflection groups $\Gamma$ whose cubes have quantum isometry groups which are not easy. For instance, for the quotient $\Gamma$ of $\mathbb Z_2^{*3}$ by the commutator subgroup of the kernel of the morphism $\mathbb Z_2^{*3}\to S_3$ mapping the generators to the transpositions, we have
\[
 G^+(S^2_\Gamma)=H_3^\Gamma\subsetneq G^+(\widehat\Gamma)
\]
and the squares of the coordinates of $G^+(\widehat\Gamma)$ do not commute.
\end{introthm}

The proof uses an explicit representation of $C(G^+(\widehat\Gamma))$ on $l^2(S_3)$. Thus this group separates the full quantum isometry groups of the cube and of the sphere, while preserving their common quantum reflection group. Its shortest relators have length $12$, and the 2 numbers in Theorem~\ref{intro-cubes} (3) are both equal to $2$.

The easy quantum groups which are invisible to the diagonal tori are those in the series $H_N^{[\infty]}\subset H_N^{\diamond k}\subset H_N^+$ from \cite{rwf}, whose tori are all free. Associated to them are the diamond spheres $S^{N-1}_{\diamond k}$, given by the relations $[a_1\ldots a_{k-2}b^2a_{k-2}\ldots a_1,c^2]=0$ between the coordinates, whose quantum isometry groups were discussed in \cite{dup}. These spheres all have $H_N^{[\infty]}$ as quantum reflection group, but their quantum isometry groups see more, and we have:

\begin{introthm}\label{intro-diamond}
For any $N\geq3$ and any $k\geq2$, the quantum isometry group of the diamond sphere $S^{N-1}_{\diamond k}$ is the easy quantum group $H_N^{\diamond k}$.
\end{introthm}

Here $H_N^{\diamond2}$ is the subgroup of $H_N^+$ given by the fact that the squares of the coordinates commute. The proof uses a partial trace computation at level $4$, and models of the diamond spheres coming from weighted trees, which allow an induction on $k$.

As a main source of examples, we have the reflection groups $D'$ from \cite{cd}, associated to the additive semigroups $D\subset\mathbb N_0$, coming from reflections placed on the integer line, commuting exactly at the distances in $D$. The corresponding cubes and spheres have $H_N^{D'}$ as quantum reflection group, they reverse the inclusions, and the cube $\widehat{D'[N]}$ is free precisely when $N$ is small. For the path $D_*=\{0,2,3,\ldots\}$ the group $D_*'[3]$ has no nontrivial relations of length smaller than $30$, but its cube is not free, and we will prove, by using these relations of length $30$, that $G^+(\widehat{D_*'[N]})=H_N^{D_*'}$ for any $N\geq3$. More generally, by using Theorem~\ref{intro-cubes} (3), we will prove that $G^+(\widehat{D'[N]})=H_N^{D'}$ for $N$ big enough, when the smallest positive element of $D$ is $\geq2$.

Finally, we come back to the right-angled Coxeter groups $\mathbb Z_2^\varepsilon$ associated to a graph $\varepsilon$, whose spheres were introduced by Speicher and Weber \cite{sw}. These groups are not symmetric, but the graph automorphisms act on them, and the semidirect product $\widehat{\mathbb Z_2^\varepsilon}\rtimes Aut(\varepsilon)$ acts on the cube. We have:

\begin{introthm}\label{intro-coxeter}
For a graph $\varepsilon$ we have $G^+(\widehat{\mathbb Z_2^\varepsilon})=\widehat{\mathbb Z_2^\varepsilon}\rtimes Aut(\varepsilon)$ precisely when the closed neighborhoods of the vertices are distinct, no nontrivial automorphism fixes a closed neighborhood pointwise, and the quantum automorphism group of $\varepsilon$ in the sense of Bichon is classical.
\end{introthm}

This applies to the path $P_4$, which is the smallest prime graph, and to $C_5,P_5$, the bull, the house and the gem, where computer verifications are available too. However, the second condition fails for some trees with $7$ vertices without twins, which are prime graphs.

The paper is organized as follows. In Sections~\ref{cubes} and~\ref{isometries} we discuss the cubes, the spheres and their affine quantum isometry groups. In Sections~\ref{tori} and~\ref{structure} we compute the diagonal tori, and we prove Theorems~\ref{intro-torus} and~\ref{intro-structure}. Section~\ref{reflection} contains the proof of Theorem~\ref{intro-reflection}. In Section~\ref{duals} we discuss the relation with the quantum isometry groups of the group duals, and in Section~\ref{rigidity} we discuss the full quantum isometry groups in general. In Section~\ref{spheres} we compute the quantum isometry groups of the spheres, and in Section~\ref{shortest} we discuss the cubes, with the counting criterion and the counterexample. Section~\ref{diamond} deals with the diamond spheres, Section~\ref{crossing} with the crossing distance examples, including the path cubes, and Section~\ref{coxeter-cubes} with the right-angled Coxeter groups.

\section{Noncommutative cubes and spheres}\label{cubes}

We use the compact quantum group formalism of Woronowicz \cite{wor}, and his Tannakian duality results from \cite{wtk}. The free real sphere $S^{N-1}_{\mathbb R,+}$ is the abstract spectrum of the following universal $C^*$-algebra:
\[
 C(S^{N-1}_{\mathbb R,+})=C^*\Big(x_1,\ldots,x_N\Big|x_i=x_i^*,\ x_1^2+\ldots+x_N^2=1\Big).
\]

A closed subspace $X\subset S^{N-1}_{\mathbb R,+}$ is called algebraic when $C(X)$ is the quotient of $C(S^{N-1}_{\mathbb R,+})$ by the ideal generated by a family of noncommutative polynomials in $x_1,\ldots,x_N$. For instance the usual sphere $S^{N-1}_\mathbb R$ is algebraic, appearing via the relations $x_ix_j=x_jx_i$. See \cite{bgo}.

We will be interested in the following discrete groups:

\begin{defn}
A symmetric reflection group is a group $\Gamma=\langle g_1,\ldots,g_N\rangle$ appearing as an intermediate quotient $\mathbb Z_2^{*N}\to\Gamma\to\mathbb Z_2^N$, with both maps preserving the standard generators, such that each $\sigma\in S_N$ produces an automorphism $g_i\to g_{\sigma(i)}$ of $\Gamma$.
\end{defn}

Here are the basic examples, at the 2 ends, and in the middle, $\mathbb Z_2^N\leftarrow\mathbb Z_2^{\circ N}\leftarrow\mathbb Z_2^{*N}$. Here $\mathbb Z_2^{\circ N}$ is the quotient of $\mathbb Z_2^{*N}$ by the half-commutation relations $abc=cba$ between the generators. Following \cite{rw}, we call $\Gamma$ uniform when its relations are preserved by all the relabelings $g_i\to g_{\varphi(i)}$, with $\varphi:\{1,\ldots,N\}\to\{1,\ldots,N\}$ arbitrary, and when it comes, as the subgroup generated by the first $N$ generators, from a group with infinitely many generators having the same property. The 3 groups above are uniform, and so are the groups from \cite{cd}, discussed in Section~\ref{crossing}.

We will need the fact that the relations can be chosen of a special form:

\begin{lem}\label{balanced}
Any symmetric reflection group $\Gamma$ can be presented, as a quotient of $\mathbb Z_2^{*N}$, by relations of the form $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$, with each index appearing as many times among $i_1,\ldots,i_k$ as among $j_1,\ldots,j_k$.
\end{lem}

\begin{proof}
Consider a relation $g_{i_1}\ldots g_{i_k}=1$ of $\Gamma$. Since we have a quotient map $\Gamma\to\mathbb Z_2^N$, each index $i$ appears an even number of times, say $2m_i$, among $i_1,\ldots,i_k$. Now let $j_1,\ldots,j_k$ be the multi-index formed by $m_i$ copies of $i,i$, for each $i$. We have then $g_{j_1}\ldots g_{j_k}=1$ already in $\mathbb Z_2^{*N}$, and our relation can be written as $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$, with the 2 sides having the same content.
\end{proof}

Given a symmetric reflection group $\Gamma$, the elements $x_i=g_i/\sqrt N$ of the group algebra $C^*(\Gamma)$ are self-adjoint, and satisfy $x_1^2+\ldots+x_N^2=1$. Thus we have an embedding $\widehat\Gamma\subset S^{N-1}_{\mathbb R,+}$, and we can talk about the following objects:

\begin{defn}
Associated to a symmetric reflection group $\Gamma$ are:
\begin{enumerate}
\item The noncommutative cube $\widehat\Gamma\subset S^{N-1}_{\mathbb R,+}$, with coordinates $x_i=g_i/\sqrt N$.

\item The noncommutative sphere $S^{N-1}_\Gamma\subset S^{N-1}_{\mathbb R,+}$, obtained via the relations $x_{i_1}\ldots x_{i_k}=x_{j_1}\ldots x_{j_k}$, for any $k$ and any $i,j$ such that $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$ in $\Gamma$, with each index appearing as many times among $i_1,\ldots,i_k$ as among $j_1,\ldots,j_k$.
\end{enumerate}
\end{defn}

The condition that the 2 sides have the same content is needed. Indeed, without it, the relations $g_i^2=g_j^2$ would give $x_i^2=x_j^2$, and so $x_i^2=1/N$, and the sphere would collapse to the cube. This is the convention from \cite{dup}, where the spheres appear via partitions having as many upper legs as lower legs in each block. For $\Gamma=\mathbb Z_2^N$ the cube is the usual cube $\{\pm1/\sqrt N\}^N$, and the sphere is the usual sphere $S^{N-1}_\mathbb R$. For $\Gamma=\mathbb Z_2^{*N}$ the cube is the free cube, and the sphere is not the free sphere. Indeed, from $g_i^2g_j=g_jg_i^2$ we obtain the relations $x_i^2x_j=x_jx_i^2$, stating that the squares of the coordinates are central. In general, these spaces are related as follows:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.6pt]
\draw (0,0) circle (1.25);
\draw[magenta,line width=1pt] (-.88,-.88) rectangle (.88,.88);
\foreach \x in {-.88,.88}\foreach \y in {-.88,.88}\fill[magenta] (\x,\y) circle (2pt);
\node at (0,-1.6) {\small$\widehat{\mathbb Z_2^2}\subset S^1_\mathbb R$};
\begin{scope}[shift={(6,0)}]
\draw (0,0) circle (1.25);
\draw[densely dashed] (0,0) circle (.95);
\foreach \a in {0,45,...,315}\fill[magenta] (\a:.95) circle (2pt);
\node at (0,-1.6) {\small$\widehat\Gamma\subset S^{N-1}_\Gamma\subset S^{N-1}_{\mathbb R,+}$};
\end{scope}
\end{tikzpicture}
\caption{The classical cube inside the classical sphere, and a symbolic picture of the general case. The cube is the part of the sphere where $x_i^2=1/N$ for any $i$.}
\label{cube-sphere}
\end{figure}

To be more precise, we have the following result:

\begin{thm}\label{cube-in-sphere}
Let $\Gamma$ be a symmetric reflection group.
\begin{enumerate}
\item The cube and the sphere are algebraic, and $\widehat\Gamma\subset S^{N-1}_\Gamma$.

\item The cube is obtained from the sphere via the relations $x_i^2=1/N$.

\item If $\Gamma'$ is a quotient of $\Gamma$, then $\widehat{\Gamma'}\subset\widehat\Gamma$ and $S^{N-1}_{\Gamma'}\subset S^{N-1}_\Gamma$.

\item The coordinates $x_1,\ldots,x_N$ are linearly independent, on both spaces.
\end{enumerate}
\end{thm}

\begin{proof}
(1) The sphere is algebraic by definition. Regarding the cube, by Lemma~\ref{balanced} its algebra $C^*(\Gamma)$ is the quotient of $C(S^{N-1}_{\mathbb R,+})$ by the relations $x_i^2=1/N$, and by the relations $x_{i_1}\ldots x_{i_k}=x_{j_1}\ldots x_{j_k}$ coming from a presentation as in Lemma~\ref{balanced}. Indeed, both sides of such relations get multiplied by the same scalar $N^{-k/2}$, when passing to the elements $g_i=\sqrt Nx_i$, which are self-adjoint unitaries. Also, any relation $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$ of $\Gamma$, and in particular any relation having the same content on both sides, gives in the same way the relation $x_{i_1}\ldots x_{i_k}=x_{j_1}\ldots x_{j_k}$, on the cube, and so $\widehat\Gamma\subset S^{N-1}_\Gamma$.

(2) This follows from the proof of (1), because the relations defining the sphere include those coming from a presentation as in Lemma~\ref{balanced}.

(3) The relations of $\Gamma$ are relations of $\Gamma'$, so this is clear from definitions.

(4) The elements $g_1,\ldots,g_N$ are distinct elements of $\Gamma$, because they have distinct images in $\mathbb Z_2^N$, so they are linearly independent in $C^*(\Gamma)$. By (1), the same holds on the sphere.
\end{proof}

\section{Affine quantum isometry groups}\label{isometries}

We discuss now the quantum symmetries of our spaces. In the classical case, any isometry of a closed subset $X\subset S^{N-1}_\mathbb R$ which spans $\mathbb R^N$ comes from an orthogonal matrix. In the noncommutative setting, quantum isometry groups were introduced by Goswami in \cite{go}, in the context of spectral triples, and the affine version below, adapted to the algebraic subspaces of the free sphere, is from \cite{bgo}. Our affine actions are given by the following definition:

\begin{defn}
An affine action of a closed subgroup $G\subset O_N^+$ on a closed subspace $X\subset S^{N-1}_{\mathbb R,+}$ is a morphism of $C^*$-algebras $\Phi:C(X)\to C(G)\otimes C(X)$ given by
\[
 \Phi(x_i)=\sum_ju_{ij}\otimes x_j
\]
where $x_i$ and $u_{ij}$ are the standard coordinates of $X$ and $G$.
\end{defn}

Such a map is automatically coassociative, and counital. The basic existence result, which is standard, is as follows:

\begin{prop}\label{existence}
For any algebraic subspace $X\subset S^{N-1}_{\mathbb R,+}$ there is a largest closed subgroup $G^+(X)\subset O_N^+$ acting affinely on $X$, called affine quantum isometry group of $X$.
\end{prop}

\begin{proof}
Let $P_\alpha$ be the polynomials defining $X$, and set $X_i=\sum_ju_{ij}\otimes x_j$, inside $C(O_N^+)\otimes C(X)$. These elements are self-adjoint, and since $u^tu=1$ we have $\sum_iX_i^2=1$. Thus a quotient $C(O_N^+)\to C(G)$ produces an action precisely when the relations $P_\alpha(X_1,\ldots,X_N)=0$ hold in $C(G)\otimes C(X)$. Now if $P_\alpha$ has degree $k$, the element $P_\alpha(X_1,\ldots,X_N)$ belongs to $C(O_N^+)\otimes E_k$, where $E_k\subset C(X)$ is the span of the monomials of degree at most $k$, which is finite dimensional. By writing this element in a basis of $E_k$, we obtain a family of noncommutative polynomial relations between the standard coordinates $u_{ij}$, and we let $C(G^+(X))$ be the quotient of $C(O_N^+)$ by these relations.

In order to check that we have a quantum group, consider the comultiplication $\Delta$ of $C(O_N^+)$, followed by the projection onto $C(G^+(X))\otimes C(G^+(X))$. Since $\Phi$ is a morphism, so is $(id\otimes\Phi)\Phi$, and this latter morphism maps $x_i\to\sum_j\Delta(u_{ij})\otimes x_j$. Thus the relations defining $G^+(X)$ are satisfied by the matrix $\Delta(u)$, and so $\Delta$ factorizes. Since the fundamental matrix is orthogonal in the quotient, we obtain a compact matrix quantum group, in the sense of \cite{wor}. Finally, the maximality is clear from the construction.
\end{proof}

Let us introduce now the semidirect products that we will be interested in. Given a symmetric reflection group $\Gamma$, the group $S_N$ acts on $\Gamma$ by automorphisms, and we can form the semidirect product quantum group $\widehat\Gamma\rtimes S_N$, in the sense of \cite{wcp}. In concrete terms, we have:

\begin{defn}
Associated to a symmetric reflection group $\Gamma$ is the quantum group $H_N^\Gamma=\widehat\Gamma\rtimes S_N$, having as algebra $C(H_N^\Gamma)=C^*(\Gamma)\otimes C(S_N)$, with fundamental representation
\[
 u_{ij}=g_i\otimes p_{ij}
\]
where $p_{ij}$ are the standard coordinates of $S_N$, given by $p_{ij}(\sigma)=\delta_{i,\sigma(j)}$.
\end{defn}

We will check in Section~\ref{structure} that this is indeed a closed subgroup of $H_N^+$. For $\Gamma=\mathbb Z_2^N$ we obtain the hyperoctahedral group $H_N$, for $\Gamma=\mathbb Z_2^{\circ N}$ we obtain the half-liberation $H_N^*$, and for $\Gamma=\mathbb Z_2^{*N}$ we obtain the quantum group $H_N^{[\infty]}$ from \cite{rw}. For $\Gamma$ uniform, we obtain the easy quantum groups from \cite{rw}.

With this notion in hand, we can define the quantum reflection group of an algebraic subspace $X\subset S^{N-1}_{\mathbb R,+}$ as being $H^+(X)=G^+(X)\cap H_N^{[\infty]}$. This is the largest closed subgroup of $H_N^{[\infty]}$ acting affinely on $X$. The formula of the action of $H_N^\Gamma$ will be important:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.5cm,y=1.2cm,>=stealth,font=\small]
\foreach \i in {1,...,5}{
 \fill (\i,1) circle (2pt); \node[above] at (\i,1.05) {$X_\i$};
 \fill (\i,0) circle (2pt); \node[below] at (\i,-.05) {$x_\i$};}
\foreach \j/\i in {1/3,2/1,3/2,4/5,5/4}\draw[->,magenta,line width=.9pt] (\j,0.08)--(\i,.92);
\node[right] at (5.6,.5) {$X_i=g_i\otimes\delta_\sigma\otimes x_{\sigma^{-1}(i)}$};
\end{tikzpicture}
\caption{The action of $H_N^\Gamma$, at a permutation $\sigma$. Each coordinate $x_j$ is moved to the position $\sigma(j)$, and multiplied by the reflection $g_{\sigma(j)}$.}
\label{action-picture}
\end{figure}

We have the following result:

\begin{thm}\label{acts}
For any symmetric reflection group $\Gamma$, the quantum group $H_N^\Gamma$ acts affinely on both the cube $\widehat\Gamma$ and the sphere $S^{N-1}_\Gamma$. Thus we have $H_N^\Gamma\subset H^+(X)$, for both $X=\widehat\Gamma,S^{N-1}_\Gamma$.
\end{thm}

\begin{proof}
Write $p_{ij}=\sum_{\sigma(j)=i}\delta_\sigma$, with $\delta_\sigma$ being the Dirac masses. The elements $X_i=\sum_ju_{ij}\otimes x_j$ are then given by $X_i=\sum_\sigma g_i\otimes\delta_\sigma\otimes x_{\sigma^{-1}(i)}$, and since the elements $\delta_\sigma$ are orthogonal projections summing up to $1$, we obtain
\[
 X_{i_1}\ldots X_{i_k}=\sum_\sigma g_{i_1}\ldots g_{i_k}\otimes\delta_\sigma\otimes x_{\sigma^{-1}(i_1)}\ldots x_{\sigma^{-1}(i_k)}.
\]

In particular we have $X_i^2=\sum_\sigma1\otimes\delta_\sigma\otimes x_{\sigma^{-1}(i)}^2$, and so $\sum_iX_i^2=1$, and in the case of the cube, $X_i^2=1/N$. Now let $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$ be a relation of $\Gamma$, having the same content on both sides. Since $\Gamma$ is symmetric, we have as well the relation $g_{\sigma^{-1}(i_1)}\ldots g_{\sigma^{-1}(i_k)}=g_{\sigma^{-1}(j_1)}\ldots g_{\sigma^{-1}(j_k)}$, for any $\sigma$, which has the same content on both sides too, and so the corresponding relation $x_{\sigma^{-1}(i_1)}\ldots=x_{\sigma^{-1}(j_1)}\ldots$ holds on both spaces. Thus, by the above formula, the elements $X_i$ satisfy the relations defining the sphere, and the relations defining the cube, from the proof of Theorem~\ref{cube-in-sphere}. Finally, $H_N^\Gamma\subset H_N^{[\infty]}$ because $\Gamma$ is a quotient of $\mathbb Z_2^{*N}$.
\end{proof}

\section{Diagonal tori of isometry groups}\label{tori}

Given a closed subgroup $G\subset U_N^+$, its diagonal torus $T\subset G$ is obtained by setting $u_{ij}=0$ for $i\neq j$. The diagonal entries $h_i=u_{ii}$ are then unitaries satisfying $\Delta(h_i)=h_i\otimes h_i$, and so we have $T=\widehat\Lambda$, where $\Lambda=\langle h_1,\ldots,h_N\rangle$ is the group generated by these elements. See \cite{cd,wor}. For $G\subset O_N^+$ we have $h_i^2=1$, so $\Lambda$ is a quotient of $\mathbb Z_2^{*N}$. As basic examples, the diagonal torus of $O_N^+$ is the free cube $\widehat{\mathbb Z_2^{*N}}$, and that of $H_N^\Gamma$ is $\widehat\Gamma$, as one can see by setting $g_i\otimes p_{ij}=0$ for $i\neq j$, which amounts in evaluating at the identity permutation.

There is a useful analogy here. The diagonal torus of $G\subset O_N^+$ is the intersection of $G$ with the diagonal torus of $O_N^+$, which is the free cube. On the other hand, by Theorem~\ref{cube-in-sphere} (2), the cube $\widehat\Gamma$ is the intersection of $S^{N-1}_\Gamma$ with the free cube, rescaled, both being obtained via the relations $x_i^2=1/N$. The situation is as follows:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,inner sep=2.5pt,font=\small]
\node (s) at (0,1.3) {$S^{N-1}_\Gamma$};
\node (c) at (0,0) {$\widehat\Gamma$};
\node (fs) at (3.2,1.3) {$S^{N-1}_{\mathbb R,+}$};
\node (fc) at (3.2,0) {$\widehat{\mathbb Z_2^{*N}}$};
\draw[->] (c)--(s);\draw[->] (fc)--(fs);\draw[->] (s)--(fs);\draw[->] (c)--(fc);
\node (g) at (7.6,1.3) {$G^+(X)$};
\node (t) at (7.6,0) {$\widehat\Gamma$};
\node (o) at (10.8,1.3) {$O_N^+$};
\node (ft) at (10.8,0) {$\widehat{\mathbb Z_2^{*N}}$};
\draw[->] (t)--(g);\draw[->] (ft)--(o);\draw[->] (g)--(o);\draw[->] (t)--(ft);
\draw[->,densely dotted,magenta,line width=1pt] (4.3,.65)--(6.5,.65);
\node[magenta,above] at (5.4,.7) {$G^+$};
\end{tikzpicture}
\caption{Cubes inside spheres, and tori inside quantum groups. Both squares are intersection diagrams, and the correspondence $X\to G^+(X)$ maps the cube to the torus.}
\label{square-picture}
\end{figure}

The precise statement, which is our first main result, is as follows:

\begin{thm}\label{torus}
Let $\Gamma$ be a symmetric reflection group, and let $X$ be one of the spaces $\widehat\Gamma\subset S^{N-1}_\Gamma$. Then the diagonal torus of $G^+(X)$ is the cube $\widehat\Gamma$, with its standard generators. The same holds for the diagonal torus of $H^+(X)$.
\end{thm}

\begin{proof}
Let $\widehat\Lambda$ be the diagonal torus of $G^+(X)$, with generators $h_1,\ldots,h_N$. Since this torus is a subgroup of $G^+(X)$, it acts on $X$, via the following formula:
\[
 x_i\to h_i\otimes x_i.
\]

Now let $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$ be a relation of $\Gamma$, with both sides having the same content. The corresponding relation holds on $X$, and is preserved by the above action, so we obtain
\[
 (h_{i_1}\ldots h_{i_k}-h_{j_1}\ldots h_{j_k})\otimes x_{i_1}\ldots x_{i_k}=0.
\]

But the monomial $x_{i_1}\ldots x_{i_k}$ is nonzero in $C(X)$, because its image in $C^*(\Gamma)$ is the group element $N^{-k/2}g_{i_1}\ldots g_{i_k}$. Thus we have $h_{i_1}\ldots h_{i_k}=h_{j_1}\ldots h_{j_k}$. Together with $h_i^2=1$, and with Lemma~\ref{balanced}, this shows that $\Lambda$ is a quotient of $\Gamma$. Conversely, by Theorem~\ref{acts} we have $H_N^\Gamma\subset G^+(X)$, so the torus $\widehat\Gamma$ of $H_N^\Gamma$ is contained in $\widehat\Lambda$, and so $\Gamma$ is a quotient of $\Lambda$. Thus $\Lambda=\Gamma$, as groups with generators. Finally, the torus of $H^+(X)$ is squeezed between the tori of $H_N^\Gamma$ and $G^+(X)$, so it is $\widehat\Gamma$ as well.
\end{proof}

This proves Theorem~\ref{intro-torus}. Observe that in the case of the cube the result can be understood as follows: the cube acts on itself via its comultiplication, $\Delta(g_i)=g_i\otimes g_i$, and this is the largest diagonal group dual acting on it. The surprise is rather on the sphere side, which is much bigger than the cube, but sees exactly the same diagonal symmetries.

The above computation does not use the symmetry of $\Gamma$, and works in fact for a much larger class of spheres. Let us call monomial sphere any $X\subset S^{N-1}_{\mathbb R,+}$ obtained by imposing a family $\mathcal R$ of relations of the following type, with $k$ depending on the relation:
\[
 x_{i_1}\ldots x_{i_k}=x_{j_1}\ldots x_{j_k}.
\]

We denote by $\Gamma_X$ the quotient of $\mathbb Z_2^{*N}$ by the relations $g_{i_1}\ldots g_{i_k}=g_{j_1}\ldots g_{j_k}$ coming from $\mathcal R$. For instance the classical, half-liberated and free spheres give $\mathbb Z_2^N$, $\mathbb Z_2^{\circ N}$ and $\mathbb Z_2^{*N}$, and the spheres $S^{N-1}_\Gamma$ give $\Gamma$, by Lemma~\ref{balanced}. Also, given a graph $\varepsilon$ on $\{1,\ldots,N\}$, the sphere $S^{N-1}_{\mathbb R,\varepsilon}$ of Speicher and Weber \cite{sw}, given by $x_ix_j=x_jx_i$ when $i,j$ are joined, produces the right-angled Coxeter group $\mathbb Z_2^\varepsilon$, given by $g_ig_j=g_jg_i$ when $i,j$ are joined. We have:

\begin{thm}\label{monomial}
For any monomial sphere $X$, the cube $\widehat{\Gamma_X}$, with coordinates $x_i=g_i/\sqrt N$, is contained in $X$, and the diagonal torus of $G^+(X)$ is $\widehat{\Gamma_X}$. In particular, for the spheres of Speicher and Weber, the diagonal torus of $G^+(S^{N-1}_{\mathbb R,\varepsilon})$ is the dual of $\mathbb Z_2^\varepsilon$.
\end{thm}

\begin{proof}
The elements $x_i=g_i/\sqrt N$ satisfy the relations from $\mathcal R$, both sides of such a relation being multiplied by $N^{-k/2}$, so $\widehat{\Gamma_X}\subset X$. The diagonal group dual $\widehat{\Gamma_X}$ acts on $X$ via $x_i\to g_i\otimes x_i$, because $g_{i_1}\ldots g_{i_k}\otimes x_{i_1}\ldots x_{i_k}=g_{j_1}\ldots g_{j_k}\otimes x_{j_1}\ldots x_{j_k}$ for the relations in $\mathcal R$, and so it is contained in the torus of $G^+(X)$. Conversely, the proof of Theorem~\ref{torus} shows that the generators of this torus satisfy the relations defining $\Gamma_X$, the monomials $x_{i_1}\ldots x_{i_k}$ being nonzero on $X$, because they are nonzero on the cube. Finally, for the spheres from \cite{sw}, the quantum isometry group is the quantum group $O_N^\varepsilon$ constructed there, and this recovers the computation of its diagonal subgroup from \cite{sw}.
\end{proof}

\section{Subgroups of semidirect products}\label{structure}

In this section we show that, inside $H_N^{[\infty]}$, a quantum group containing $S_N$ is determined by its diagonal torus. We use the Hopf $*$-algebra $\mathcal A=\mathbb C[\mathbb Z_2^{*N}]\otimes C(S_N)$ of polynomial functions on $H_N^{[\infty]}$, which is spanned by the elements $g\otimes\delta_\sigma$, with $g\in\mathbb Z_2^{*N}$ and $\sigma\in S_N$. For generalities on Hopf algebras, quotients and Hopf ideals, see \cite{asc,nat}. All the quotient computations below are done at the level of the polynomial Hopf algebras, the $C^*$-algebras being the universal completions. We denote by $\sigma(g)$ the action of $S_N$ on $\mathbb Z_2^{*N}$, given by $g_i\to g_{\sigma(i)}$.

\begin{lem}\label{coproduct}
The comultiplication of $\mathcal A$ is given by the following formula:
\[
 \Delta(g\otimes\delta_\sigma)=\sum_{\tau\rho=\sigma}(g\otimes\delta_\tau)\otimes(\tau^{-1}(g)\otimes\delta_\rho)
\]
with the sum being over the pairs of permutations $\tau,\rho$ satisfying $\tau\rho=\sigma$.
\end{lem}

\begin{proof}
The right-hand side is multiplicative in the pair $(g,\sigma)$, so it is enough to check the formula on generators. For $g=1$ this is the comultiplication of $C(S_N)$. For $g=g_i$, after summing over $\sigma$, the right-hand side becomes $\sum_\tau(g_i\otimes\delta_\tau)\otimes(g_{\tau^{-1}(i)}\otimes1)$. On the other hand, with $u_{ij}=g_i\otimes p_{ij}$, we have $\Delta(g_i\otimes1)=\Delta(\sum_ju_{ij})=\sum_ku_{ik}\otimes(g_k\otimes1)$, and since $p_{ik}(\tau)=1$ precisely when $k=\tau^{-1}(i)$, the 2 formulae agree. Finally, the elements $g_i\otimes\delta_\sigma=(g_i\otimes1)(1\otimes\delta_\sigma)$ generate $\mathcal A$.
\end{proof}

We can now prove the structure result. Recall that $H_N^\Gamma=\widehat\Gamma\rtimes S_N$, with $\Gamma$ being a quotient of $\mathbb Z_2^{*N}$ which is invariant under $S_N$, which we call a symmetric quotient.

\begin{thm}\label{semidirect}
The closed subgroups $S_N\subset K\subset H_N^{[\infty]}$ are exactly the quantum groups $H_N^\Gamma$, with $\Gamma$ being a symmetric quotient of $\mathbb Z_2^{*N}$, and $\widehat\Gamma$ is the diagonal torus of $K$. Moreover, we have $H_N\subset K$ precisely when $\Gamma\to\mathbb Z_2^N$.
\end{thm}

This result is a version of the central support theorem of Raum and Weber \cite[Theorem 3.1]{rw}, for the quantum groups containing $S_N$. Here is a direct proof:

\begin{proof}
Let $\Gamma=\mathbb Z_2^{*N}/M$, with $M$ normal and $S_N$-invariant, and let $J\subset\mathbb C[\mathbb Z_2^{*N}]$ be the kernel of the quotient map onto $\mathbb C[\Gamma]$. Since $J$ is spanned by the elements $g-gm$ with $m\in M$, which are mapped into $J$ by the automorphisms $\tau^{-1}$, Lemma~\ref{coproduct} shows that $J\otimes C(S_N)$ is a Hopf ideal, with the quotient being $\mathbb C[\Gamma]\otimes C(S_N)$. Thus $H_N^\Gamma$ is a closed subgroup of $H_N^{[\infty]}$, which clearly contains $S_N$, and whose torus is $\widehat\Gamma$.

Conversely, let $S_N\subset K\subset H_N^{[\infty]}$, and let $I\subset\mathcal A$ be the corresponding Hopf ideal. Since the elements $1\otimes\delta_\sigma$ belong to $\mathcal A$, by multiplying by them we see that $I$ is spanned by its elements of type $a\otimes\delta_\sigma$, with $a\in\mathbb C[\mathbb Z_2^{*N}]$. Since $S_N\subset K$, the restriction map $r=\varepsilon\otimes id:\mathcal A\to C(S_N)$ vanishes on $I$, and so $(id\otimes r)\Delta(I)\subset I\otimes C(S_N)$. Now for $a\otimes\delta_\sigma\in I$, Lemma~\ref{coproduct} gives
\[
 (id\otimes r)\Delta(a\otimes\delta_\sigma)=\sum_\tau(a\otimes\delta_\tau)\otimes\delta_{\tau^{-1}\sigma}
\]
and so $a\otimes\delta_\tau\in I$, for any $\tau$. Thus $I=J\otimes C(S_N)$, for a certain ideal $J$. Now the diagonal torus of $K$ is obtained by killing the elements $u_{ij}^2=1\otimes p_{ij}$ with $i\neq j$, which amounts in evaluating at the identity of $S_N$. Thus the algebra of the torus is $\mathbb C[\mathbb Z_2^{*N}]/J$. But this algebra is $\mathbb C[\Lambda]$, for a certain quotient $\Lambda$ of $\mathbb Z_2^{*N}$, and so $J$ is the kernel of $\mathbb C[\mathbb Z_2^{*N}]\to\mathbb C[\Lambda]$. Also, the restriction $r$ on the left gives $(r\otimes id)\Delta(I)\subset C(S_N)\otimes I$, and Lemma~\ref{coproduct} shows that this means $\tau(J)\subset J$ for any $\tau$. Thus $\Lambda$ is a symmetric quotient, and $K=H_N^\Lambda$.

Finally, by what we just proved, we have $H_N^\Gamma\subset H_N^{\Gamma'}$ precisely when $\Gamma$ is a quotient of $\Gamma'$. With $\Gamma=\mathbb Z_2^N$, this gives the last assertion.
\end{proof}

This proves Theorem~\ref{intro-structure}. The situation can be summarized as follows, as in \cite{cd}:

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,inner sep=3pt,font=\small]
\node (whole) at (0,1.38) {$K=\widehat\Gamma\rtimes S_N$};
\node (real) at (-3.0,0) {$S_N$};
\node (diag) at (3.0,0) {$\widehat\Gamma$};
\node (signs) at (0,-1.30) {$\{1\}$};
\draw[->] (signs)--(real);\draw[->] (signs)--(diag);
\draw[->] (real)--(whole);\draw[->] (diag)--(whole);
\node[anchor=east] at (-3.45,0) {permutations};
\node[anchor=west] at (3.45,0) {diagonal torus};
\draw[->,densely dotted,magenta,line width=1pt] (whole.east) .. controls (2.6,1.4) and (3.3,.9) .. (diag.north);
\end{tikzpicture}
\caption{A quantum group $S_N\subset K\subset H_N^{[\infty]}$ is generated by $S_N$ and by its diagonal torus, and is determined by this torus.}
\label{generation-picture}
\end{figure}

As a first consequence, the inclusions between the quantum groups $H_N^\Gamma$ are as follows:

\begin{thm}\label{inclusions}
For symmetric quotients $\Gamma,\Gamma'$ of $\mathbb Z_2^{*N}$ we have $H_N^\Gamma\subset H_N^{\Gamma'}$ precisely when $\Gamma$ is a quotient of $\Gamma'$, compatibly with the generators. Also, we have $H_N^\Gamma=\langle S_N,\widehat\Gamma\rangle$.
\end{thm}

\begin{proof}
The first assertion was established in the above proof. As for the second one, the quantum group $\langle S_N,\widehat\Gamma\rangle$ is contained in $H_N^\Gamma$, and contains $S_N$, so it is of the form $H_N^\Lambda$. Its torus $\widehat\Lambda$ contains $\widehat\Gamma$, and is contained in the torus of $H_N^\Gamma$, which is $\widehat\Gamma$, so $\Lambda=\Gamma$.
\end{proof}

\section{The quantum reflection groups}\label{reflection}

We can now compute the quantum reflection groups of our cubes and spheres. The result, which is the main result of this paper, is as follows:

\begin{thm}\label{main}
For any symmetric reflection group $\Gamma$ we have
\[
 H^+(\widehat\Gamma)=H^+(S^{N-1}_\Gamma)=H_N^\Gamma
\]
and so the cube and the sphere have the same quantum reflection group.
\end{thm}

\begin{proof}
Let $X$ be the cube or the sphere, and set $K=H^+(X)$. By Theorem~\ref{acts} we have $S_N\subset H_N\subset H_N^\Gamma\subset K\subset H_N^{[\infty]}$. Thus by Theorem~\ref{semidirect} we have $K=H_N^\Lambda$, with $\widehat\Lambda$ being the diagonal torus of $K$. But by Theorem~\ref{torus} this torus is $\widehat\Gamma$, so $\Lambda=\Gamma$, and $K=H_N^\Gamma$.
\end{proof}

This answers the question from \cite[Section 6]{dup}, regarding the quantum reflection groups. For uniform $\Gamma$, the cube part goes back to Raum and Weber \cite[Theorem 6.6]{rwc}, who computed the largest subgroup of $H_N^{[\infty]}$ acting isometrically on the uniform group duals. In other words, the quantum reflection group of the cube, or of the sphere, is generated by the permutations of the coordinates, and by the cube itself, acting on itself, or on the sphere, by multiplication. Observe that the proof uses in an essential way the sphere side too: it is the cube which controls the diagonal symmetries of the sphere, and not vice versa.

In the uniform case, we obtain in this way the easy quantum groups from \cite{rw}:

\begin{cor}\label{easy-realization}
The easy quantum groups $H_N\subset G\subset H_N^{[\infty]}$ appear as quantum reflection groups of noncommutative cubes, and of noncommutative spheres, namely
\[
 H_N^\Gamma=H^+(\widehat\Gamma)=H^+(S^{N-1}_\Gamma)
\]
with $\Gamma$ ranging over the uniform reflection groups.
\end{cor}

\begin{proof}
This follows indeed from Theorem~\ref{main}, and from the results in \cite{rw}, stating that the easy quantum groups $H_N\subset G\subset H_N^{[\infty]}$ are the quantum groups $H_N^\Gamma$ with $\Gamma$ uniform.
\end{proof}

As an example, for $\Gamma=\mathbb Z_2^N$ we obtain that the classical cube and the classical sphere both have $H_N$ as quantum reflection group. For $\Gamma=\mathbb Z_2^{\circ N}$ we obtain $H_N^*$, and for $\Gamma=\mathbb Z_2^{*N}$ we obtain $H_N^{[\infty]}$, for the free cube, and for the sphere with central squares.

Let us record now the functoriality properties of our construction:

\begin{thm}\label{functorial}
The correspondences $\Gamma\to\widehat\Gamma,S^{N-1}_\Gamma,H_N^\Gamma$ are injective, and for symmetric reflection groups $\Gamma,\Gamma'$ the following conditions are equivalent:
\begin{enumerate}
\item $\Gamma$ is a quotient of $\Gamma'$, compatibly with the generators.

\item $\widehat\Gamma\subset\widehat{\Gamma'}$.

\item $S^{N-1}_\Gamma\subset S^{N-1}_{\Gamma'}$.

\item $H_N^\Gamma\subset H_N^{\Gamma'}$.
\end{enumerate}
\end{thm}

\begin{proof}
We have $(1)\iff(2)\iff(4)$ by Theorem~\ref{inclusions}, and by the fact that an inclusion of cubes is a quotient map of group algebras, compatible with the generators. Also, $(1)\implies(3)$ is clear from definitions. Finally, assume $(3)$. By Theorem~\ref{cube-in-sphere} (2) we obtain $\widehat\Gamma\subset\widehat{\Gamma'}$, by imposing the relations $x_i^2=1/N$ on both sides, and so $(2)$ holds. The injectivity assertions follow from these equivalences.
\end{proof}

This proves Theorem~\ref{intro-reflection}. Summarizing, the cube/sphere correspondence $\widehat\Gamma\to S^{N-1}_\Gamma$ preserves all the information, and the quantum reflection groups are the same on both sides.

\section{Group duals and Cayley graphs}\label{duals}

The cube $\widehat\Gamma$ is the dual of a discrete group, and its quantum isometries can be studied with the methods of noncommutative geometry too. Given a discrete group $\Gamma$, with a finite generating set $S=S^{-1}$ not containing $1$, Bhowmick and Skalski constructed in \cite{bhs} the quantum isometry group $G^+(\widehat\Gamma)$ of the corresponding spectral triple, with Dirac operator given by the word length. As explained in \cite{qiso}, following \cite{rva}, this is the compact quantum group generated by a unitary matrix $u=(u_{ts})_{t,s\in S}$, universal with the property that the following vectors are fixed by the tensor powers $u^{\otimes k}$:
\[
 \xi_k\in(\mathbb C^S)^{\otimes k},\qquad\xi_k(s_1,\ldots,s_k)=\delta_{s_1\ldots s_k,1}.
\]

Equivalently, $G^+(\widehat\Gamma)$ is the universal compact quantum group acting on the group algebra, by preserving the canonical trace, and the linear span of $S$. In our situation $S=\{g_1,\ldots,g_N\}$, and we have:

\begin{prop}\label{identification}
For a symmetric reflection group $\Gamma$, the affine quantum isometry group of the cube $\widehat\Gamma$ is the quantum isometry group $G^+(\widehat\Gamma)$ from \cite{bhs,qiso}, with respect to the generating set $S=\{g_1,\ldots,g_N\}$. The same holds for the right-angled Coxeter groups, and more generally for any quotient $\mathbb Z_2^{*N}\to\Gamma\to\mathbb Z_2^N$.
\end{prop}

\begin{proof}
For a closed subgroup $G\subset O_N^+$, set $X_i=\sum_ju_{ij}\otimes g_j$, and for a multi-index $I=(i_1,\ldots,i_k)$ write $X_I=X_{i_1}\ldots X_{i_k}$ and $g_I=g_{i_1}\ldots g_{i_k}$. We have $X_I=\sum_Ju_{IJ}\otimes g_J$, with $u_{IJ}=u_{i_1j_1}\ldots u_{i_kj_k}$, and the coefficient of $1\otimes1$ in $X_I$ is $c_I=(u^{\otimes k}\xi_k)_I$.

Assume first that $G$ acts affinely on the cube. For $g_I=1$ we have $X_I=1$, and so $c_I=1$. On the other hand, since $u^{\otimes k}$ is unitary, we have
\[
 \sum_Ic_I^*c_I=\sum_{J,J'}\xi_k(J)\xi_k(J')\sum_Iu_{IJ}^*u_{IJ'}=\sum_J\xi_k(J)^2
\]
and this is the number of multi-indices $J$ with $g_J=1$. Since the terms with $g_I=1$ already sum up to this number, we obtain $c_I=0$ for $g_I\neq1$. Thus $u^{\otimes k}\xi_k=\xi_k$, for any $k$.

Conversely, assume that $u^{\otimes k}\xi_k=\xi_k$ for any $k$, with $u$ unitary. Then $u$ has self-adjoint entries, by \cite{qiso}, the generators being involutions, so $G\subset O_N^+$. Also, the above computation shows that $(id\otimes tr)(X_I)=\delta_{g_I,1}$. Now if $g_I=g_J$, the element $Y=X_I-X_J$ satisfies $(id\otimes tr)(Y^*Y)=1-1-1+1=0$, the 4 products involved coming from words representing $1$. But for $Y=\sum_ga_g\otimes g$ we have $(id\otimes tr)(Y^*Y)=\sum_ga_g^*a_g$, so $Y=0$. Thus $g_i\to X_i$ defines a morphism, which is an affine action. Since the trace is only used on finite sums, its faithfulness on the full group algebra is not needed, and the symmetry of $\Gamma$ was not used either. For the relation with the word length construction, see \cite[Proposition 3.4]{rva}. Finally, the conventions in \cite{bhs,qiso} use right coactions, $\alpha(s)=\sum_tt\otimes u_{ts}$, but the universal property is in both cases the condition $u^{\otimes k}\xi_k=\xi_k$, so the 2 quantum groups coincide.
\end{proof}

As a first consequence, the results from \cite{qiso,rva} apply to our cubes. In particular, the representation theory of $G^+(\widehat\Gamma)$ only depends on the Cayley graph of the pair $(\Gamma,S)$, which is the graph having $\Gamma$ as vertex set, with edges $g-gs$ for $s\in S$. Let us first record the basic computations:

\begin{prop}\label{exceptions}
The affine quantum isometry groups of the classical and free cubes are
\[
 G^+(\widehat{\mathbb Z_2^N})=\bar O_N,\qquad G^+(\widehat{\mathbb Z_2^{*N}})=H_N^+
\]
while for the classical sphere we have $G^+(S^{N-1}_\mathbb R)=O_N$.
\end{prop}

\begin{proof}
The result for the free cube is from \cite{bs2}, see also \cite{qiso}, and the result for the classical sphere is from \cite{bgo}. In both cube cases, since $x_i=g_i/\sqrt N$, an action amounts in having a morphism $g_i\to G_i=\sum_ku_{ik}\otimes g_k$, with $u$ being the fundamental representation of a closed subgroup $G\subset O_N^+$. We have the following formula:
\[
 G_i^2=\sum_ku_{ik}^2\otimes1+\sum_{k\neq l}u_{ik}u_{il}\otimes g_kg_l.
\]

For the free cube, the elements $1$ and $g_kg_l$ with $k\neq l$ are distinct, so the condition $G_i^2=1$ means $u_{ik}u_{il}=0$ for $k\neq l$. By applying the antipode, the same happens on the columns, and since these are the only relations to be checked, we obtain $H_N^+$. For the classical cube we have $g_kg_l=g_lg_k$, so the condition $G_i^2=1$ means $u_{ik}u_{il}=-u_{il}u_{ik}$ for $k\neq l$, and the same holds for the columns. Also, the coefficient of $g_kg_l$ in $G_iG_j-G_jG_i$, with $k\neq l$, must vanish, which reads
\[
 [u_{ik},u_{jl}]=[u_{jk},u_{il}]
\]
with $[a,b]=ab-ba$. By applying the antipode, and then relabeling, we obtain $[u_{ik},u_{jl}]=[u_{il},u_{jk}]$ for $i\neq j$, and so for $i\neq j,k\neq l$ we have $[u_{jk},u_{il}]=[u_{il},u_{jk}]$, so both commutators vanish. Thus $G\subset\bar O_N$, and conversely $\bar O_N$ satisfies these relations, the coefficient of $1$ in $G_iG_j-G_jG_i$ vanishing due to $uu^t=1$.
\end{proof}

Observe that the classical cube result at $N=2$ is in agreement with \cite{qiso}, where the quantum isometry group of the dual of the Klein group is shown to be $O_2^{-1}=\bar O_2$, which is isomorphic to $H_2^+$. The above computation extends to the cubes of the right-angled Coxeter groups $\mathbb Z_2^\varepsilon$ from \cite{sw}, which are not symmetric, but to which Proposition~\ref{identification} applies, its proof not using the symmetry:

\begin{prop}\label{coxeter}
Let $\varepsilon$ be a graph on $\{1,\ldots,N\}$, and let $u$ be the fundamental representation of the quantum isometry group of the cube $\widehat{\mathbb Z_2^\varepsilon}$. Then for $k\neq l$ we have
\[
 u_{ik}u_{il}=-u_{il}u_{ik}\ \ (k,l\ \text{joined}),\qquad u_{ik}u_{il}=0\ \ (k,l\ \text{not joined})
\]
and the same relations hold on the columns. For the complete graph we obtain $\bar O_N$, and for the empty graph we obtain $H_N^+$.
\end{prop}

\begin{proof}
In the formula of $G_i^2$ from the proof of Proposition~\ref{exceptions}, the elements $g_kg_l$ with $k<l$ are distinct, and different from $1$, and we have $g_kg_l=g_lg_k$ precisely when $k,l$ are joined. Thus the condition $G_i^2=1$ gives the relations in the statement, and the antipode gives the same relations on the columns. The last assertion follows from Proposition~\ref{exceptions}.
\end{proof}

Thus, the quantum isometry group of the cube of $\mathbb Z_2^\varepsilon$, which is the quantum isometry group of the dual of a right-angled Coxeter group, in the sense of \cite{bhs}, interpolates between $\bar O_N$ and $H_N^+$, with anticommutation relations along the edges of the graph, and with hyperoctahedral relations along the non-edges. Computing it in general would be interesting, see \cite{gma} for some Coxeter groups, and \cite{sw} for related questions regarding partial anticommutation relations. We will come back to this question in Section~\ref{coxeter-cubes}. In general, we have the following result, from \cite{rva}:

\begin{prop}\label{planar}
The tensor category of $G^+(\widehat\Gamma)$ is the category of planar bi-labeled graphs of the Cayley graph of $(\Gamma,\{g_1,\ldots,g_N\})$. In particular, if 2 symmetric reflection groups have isomorphic Cayley graphs, the quantum isometry groups of their cubes are monoidally equivalent, with the fundamental representations corresponding to each other.
\end{prop}

\begin{proof}
This follows from Proposition~\ref{identification}, and from the results in \cite{rva}, see \cite[Proposition 1.2]{qiso}. The 2 quantum groups come indeed, via \cite{wtk}, from fiber functors on the same tensor category, and so are monoidally equivalent, in the sense of \cite{bdv}.
\end{proof}

At $N=2$ this gives a complete answer. Let $D_m=\langle a,b\,|\,a^2=b^2=(ab)^m=1\rangle$ be the dihedral group of order $2m$, with $D_\infty=\mathbb Z_2*\mathbb Z_2$, and with $D_2=\mathbb Z_2\times\mathbb Z_2$. The Cayley graph of $D_m$, with respect to $a,b$, is the cycle with $2m$ vertices, with the edges labeled alternatingly by $a$ and $b$, which is also the Cayley graph of $\mathbb Z_{2m}$, with respect to $g,g^{-1}$:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.9pt,>=stealth]
\foreach \k in {0,...,7}{
 \pgfmathtruncatemacro{\r}{mod(\k,2)}
 \ifnum\r=0 \draw[magenta,line width=1.4pt] (45*\k:1.3)--(45*\k+45:1.3);
 \else \draw[blue,line width=1.4pt] (45*\k:1.3)--(45*\k+45:1.3);\fi}
\foreach \k in {0,...,7}\fill (45*\k:1.3) circle (2.2pt);
\node[magenta] at (22.5:1.65) {$a$};\node[blue] at (67.5:1.65) {$b$};
\node at (0,-1.95) {\small$D_4$, with $a,b$};
\begin{scope}[shift={(5.5,0)}]
\foreach \k in {0,...,7}\draw[->,brown,line width=1.2pt] (45*\k:1.3)--(45*\k+43:1.3);
\foreach \k in {0,...,7}\fill (45*\k:1.3) circle (2.2pt);
\node[brown] at (22.5:1.65) {$g$};
\node at (0,-1.95) {\small$\mathbb Z_8$, with $g,g^{-1}$};
\end{scope}
\end{tikzpicture}
\caption{The Cayley graphs of $D_4$ and of $\mathbb Z_8$ are both the cycle with $8$ vertices. Thus the quantum isometry groups of their duals are monoidally equivalent.}
\label{cycle-picture}
\end{figure}

We first classify the symmetric reflection groups with 2 generators:

\begin{prop}\label{two}
The symmetric reflection groups with $N=2$ are the dihedral groups $D_m$ with $m\in\{2,4,6,\ldots,\infty\}$, with their 2 standard reflections as generators.
\end{prop}

\begin{proof}
Such a group is a quotient of $D_\infty=\mathbb Z_2*\mathbb Z_2=\langle a,b\rangle$ by a normal subgroup $M$ contained in the kernel of the map $D_\infty\to\mathbb Z_2^2$. This kernel is the subgroup generated by $(ab)^2$, and its subgroups are generated by the elements $(ab)^m$ with $m$ even, and are normal and invariant under $a\leftrightarrow b$, because $a(ab)a=b(ab)b=(ab)^{-1}$. Thus $\Gamma=D_m$ with $m$ even, or $m=\infty$.
\end{proof}

We can now compute the quantum isometry groups of the cubes, at $N=2$:

\begin{thm}\label{dihedral}
The quantum isometry groups of the cubes with $N=2$ are as follows:
\begin{enumerate}
\item For $m=2$ we obtain the twisted orthogonal group $\bar O_2$.

\item For $m=4,6,8,\ldots$ we obtain the semidirect product $H_2^{D_m}=\widehat{D_m}\rtimes S_2$.

\item For $m=\infty$ we obtain the free hyperoctahedral group $H_2^+$.
\end{enumerate}
In particular, outside the $2$ exceptional cases, $G^+(\widehat\Gamma)=H_2^\Gamma$, which is easy.
\end{thm}

\begin{proof}
The cases $m=2,\infty$ follow from Proposition~\ref{exceptions}. For $m\geq4$ even, the Cayley graph of $D_m$ is the cycle with $2m$ vertices, which is the Cayley graph of $\mathbb Z_{2m}$. Since $2m\neq4$, the quantum isometry group of the dual of $\mathbb Z_{2m}$ is the dihedral group $\mathbb Z_{2m}\rtimes\mathbb Z_2$, of order $4m$, by \cite{bhs}, see \cite[Proposition 1.4]{qiso}. By Proposition~\ref{planar}, the quantum group $G^+(\widehat{D_m})$ is monoidally equivalent to this group, and since both are of Kac type, the irreducible representations have the same dimensions on both sides. Thus $G^+(\widehat{D_m})$ is finite, of dimension $4m$. But by Theorem~\ref{acts} it contains $H_2^{D_m}$, whose dimension is $2m\cdot2=4m$, so the inclusion is an equality. Finally, $D_m$ is uniform, being the group $\langle g_1,g_2\rangle$ inside the group with relations $g_i^2=(g_ig_j)^m=1$, which is invariant under relabelings, and so $H_2^{D_m}$ is easy.
\end{proof}

\section{Rigidity of the diagonal tori}\label{rigidity}

We discuss now the full quantum isometry groups $G^+(X)$ in general, for both cubes and spheres. Observe that in all the cases computed in Section~\ref{duals}, the torus is indeed the cube, as predicted by Theorem~\ref{torus}. Thus, the cubes $\widehat{\mathbb Z_2^N}$ and $\widehat{\mathbb Z_2^{*N}}$ are the tori of several quantum groups, and this is the reason for the above phenomena. In order to discuss the general case, recall that the easy quantum groups $H_N\subset G\subset O_N^+$ were classified in \cite{rwf}, the list being formed by $O_N,O_N^*,O_N^+$, by the quantum groups $H_N^\Gamma$ with $\Gamma$ uniform, and by a series $H_N^{[\infty]}\subset H_N^{\diamond k}\subset H_N^+$. Their diagonal tori are as follows:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$G$&$O_N$&$O_N^*$&$O_N^+,H_N^{\diamond k},H_N^+$&$H_N^\Gamma$\\
\hline
$T$&$\widehat{\mathbb Z_2^N}$&$\widehat{\mathbb Z_2^{\circ N}}$&$\widehat{\mathbb Z_2^{*N}}$&$\widehat\Gamma$\\
\hline
\end{tabular}
\end{center}

Indeed, for $O_N$ and $O_N^*$ the diagonal entries must commute, respectively half-commute, and the quantum groups in the middle are squeezed between $H_N^{[\infty]}$ and $O_N^+$, whose tori are both free. Since the tori of the quantum groups $H_N^\Gamma$ are all distinct, by Theorem~\ref{semidirect}, we obtain:

\begin{prop}\label{rigid}
Let $\Gamma$ be a uniform reflection group, different from $\mathbb Z_2^N,\mathbb Z_2^{\circ N},\mathbb Z_2^{*N}$. Then $H_N^\Gamma$ is the only easy quantum group $H_N\subset G\subset O_N^+$ whose diagonal torus is $\widehat\Gamma$.
\end{prop}

\begin{proof}
This is clear from the above table, and from Theorem~\ref{semidirect}.
\end{proof}

Observe that for a symmetric reflection group $\Gamma$ which is not uniform, no easy quantum group has $\widehat\Gamma$ as diagonal torus. Thus, by Theorem~\ref{torus}, the quantum groups $G^+(\widehat\Gamma)$ and $G^+(S^{N-1}_\Gamma)$ are never easy, in this case. In the uniform case, we have:

\begin{thm}\label{easy-reduction}
Let $\Gamma$ be a uniform reflection group, and $X=\widehat\Gamma,S^{N-1}_\Gamma$.
\begin{enumerate}
\item If $\Gamma\neq\mathbb Z_2^N,\mathbb Z_2^{\circ N},\mathbb Z_2^{*N}$ and $G^+(X)$ is easy, then $G^+(X)=H_N^\Gamma$.

\item For the cube, if $\Gamma\neq\mathbb Z_2^N$ then $G^+(\widehat\Gamma)\subset H_N^+$, and if $\Gamma\neq\mathbb Z_2^N,\mathbb Z_2^{*N}$ and $G^+(\widehat\Gamma)$ is easy, then $G^+(\widehat\Gamma)=H_N^\Gamma$.
\end{enumerate}
\end{thm}

\begin{proof}
(1) Since $H_N\subset H_N^\Gamma\subset G^+(X)$, this follows from Theorem~\ref{torus} and Proposition~\ref{rigid}.

(2) If 2 distinct generators of $\Gamma$ commute then, $\Gamma$ being symmetric, all of them commute, and so $\Gamma=\mathbb Z_2^N$. Thus, when $\Gamma\neq\mathbb Z_2^N$, the generators $g_k,g_l$ with $k\neq l$ do not commute. Thus the elements $1$ and $g_kg_l$ with $k\neq l$ are distinct, the latter having distinct images in $\mathbb Z_2^N$ for distinct pairs $\{k,l\}$, and the proof of Proposition~\ref{exceptions} gives $G^+(\widehat\Gamma)\subset H_N^+$. If $G^+(\widehat\Gamma)$ is easy, it is therefore either one of the quantum groups $H_N^{\diamond k}$, having a free torus, or is contained in $H_N^{[\infty]}$, and then it is equal to $H_N^\Gamma$, by Theorem~\ref{main}.
\end{proof}

In view of these results, the natural question, raised in \cite{dup}, is that of deciding whether $G^+(X)$ is easy, for our cubes and spheres. For the nonclassical cubes at $N=2$ this is true, by Theorem~\ref{dihedral}. We will see in Section~\ref{spheres} that the answer is positive for the spheres, and in Section~\ref{shortest} that it can be negative for the cubes. For the cubes, by Proposition~\ref{planar}, this is a question about the category of planar bi-labeled graphs of the Cayley graph of $(\Gamma,\{g_1,\ldots,g_N\})$, namely whether this category is spanned by the maps associated to partitions.

We will prove now that the answer is positive for 2 families of groups. Since $G^+(\widehat\Gamma)\subset H_N^+$ when $\Gamma\neq\mathbb Z_2^N$, by Theorem~\ref{easy-reduction}, and since $H^+(\widehat\Gamma)=H_N^\Gamma$, by Theorem~\ref{main}, what we need is a criterion for a closed subgroup $G\subset H_N^+$ to be inside $H_N^{[\infty]}$. With $p_{ij}=u_{ij}^2$, which form a magic matrix, we have:

\begin{lem}\label{criterion}
A closed subgroup $G\subset H_N^+$ is contained in $H_N^{[\infty]}$ precisely when the squares $p_{ij}$ are central in $C(G)$, and this happens precisely when
\[
 p_{ix}u_{jb}p_{iz}=0
\]
for any $i\neq j$, and any pairwise distinct indices $x,b,z$.
\end{lem}

\begin{proof}
In $C(H_N^{[\infty]})=C^*(\mathbb Z_2^{*N})\otimes C(S_N)$ we have $p_{ij}=1\otimes p_{ij}$, which is central. Conversely, assume that the squares are central, and set $g_i=\sum_ju_{ij}$. Since the distinct entries on a row have product $0$, we have $g_i=g_i^*$ and $g_i^2=\sum_jp_{ij}=1$, and also $g_ip_{ij}=u_{ij}^3=u_{ij}$. Since the elements $p_{ij}$ form a commuting magic matrix, which commutes with the elements $g_i$, we obtain a morphism $C^*(\mathbb Z_2^{*N})\otimes C(S_N)\to C(G)$, given by $g_i\otimes p_{ij}\to u_{ij}$, and so $G\subset H_N^{[\infty]}$.

Regarding the second equivalence, if the squares are central then $p_{ix}u_{jb}p_{iz}=u_{jb}p_{ix}p_{iz}=0$. Conversely, fix $i$, and set $P_x=p_{ix}$. For $j\neq i$ we have $u_{jb}P_b=u_{jb}u_{ib}u_{ib}=0$, and similarly $P_bu_{jb}=0$, the entries $u_{jb},u_{ib}$ being on the same column. Thus we have
\[
 u_{jb}=\sum_{x,z\neq b}P_xu_{jb}P_z=\sum_{x\neq b}P_xu_{jb}P_x
\]
by our assumption, so $u_{jb}$ commutes with the projections $P_x$. For $j=i$ this is clear, so the squares are central.
\end{proof}

We will also use the following elementary observation. If $X_i=\sum_ju_{ij}\otimes g_j$ is the action of $G^+(\widehat\Gamma)$, and $g_{i_1}\ldots g_{i_m}=g_{k_1}\ldots g_{k_m}$ is a relation of $\Gamma$, then $X_I=X_K$ with the notations from Proposition~\ref{identification}. Thus, if $J$ is the only multi-index of length $m$ such that $g_J$ is a given element of $\Gamma$, by identifying the coefficients of $g_J$ we obtain:
\[
 u_{i_1j_1}\ldots u_{i_mj_m}=u_{k_1j_1}\ldots u_{k_mj_m}.
\]

We can now prove our result. We denote by $C_N^s$ the quotient of $\mathbb Z_2^{*N}$ by the relations $(g_ig_j)^{2s}=1$, which is a Coxeter group, uniform in the sense of \cite{rw}, with $C_2^s=D_{2s}$.

\begin{thm}\label{families}
For the following groups $\Gamma$, the quantum isometry group of the cube is $G^+(\widehat\Gamma)=H_N^\Gamma$, which is easy:
\begin{enumerate}
\item The half-commutative group $\mathbb Z_2^{\circ N}$, with $H_N^\Gamma=H_N^*$, as in \cite[Theorem 4.7]{dup}.

\item The Coxeter groups $C_N^s$, with $s\geq2$.
\end{enumerate}
\end{thm}

\begin{proof}
In both cases $G=G^+(\widehat\Gamma)$ is contained in $H_N^+$, and by Theorem~\ref{main} it is enough to prove that $G\subset H_N^{[\infty]}$.

(1) This is from \cite{dup}, and here is a simple new proof. The group $\mathbb Z_2^{\circ N}$ is isomorphic to $\mathbb Z^{N-1}\rtimes\mathbb Z_2$, via $g_i(x)=-x+c_i$, with $c_1=0$ and $c_i=e_{i-1}$, see \cite{cd}. In this model $g_ag_bg_a(x)=-x+2c_a-c_b$, and we see that for $a\neq b$ the only word of length $3$ representing $g_ag_bg_a$ is $aba$. Since $g_ig_jg_k=g_kg_jg_i$, the above observation gives, for any $i,j,k$ and $a\neq b$:
\[
 u_{ia}u_{jb}u_{ka}=u_{ka}u_{jb}u_{ia}.
\]

For $k\neq i$ we have $u_{ia}u_{ka}=0$, so by multiplying on the left by $u_{ia}$, and then on the right by $u_{ka}$, we obtain $p_{ia}u_{jb}p_{ka}=0$. By summing over $k\neq i$ we obtain $p_{ia}u_{jb}(1-p_{ia})=0$, and so $p_{ia}u_{jb}=p_{ia}u_{jb}p_{ia}$. By taking adjoints, $p_{ia}$ commutes with $u_{jb}$ for $b\neq a$, and also for $b=a$, by orthogonality on the columns. Thus the squares are central.

(2) Let $i\neq j$, and consider the relation $(g_ig_j)^s=(g_jg_i)^s$, between words of length $2s$. By the solution of the word problem for Coxeter groups \cite{hum}, any 2 reduced expressions of an element are related by braid moves, which here replace an alternating word of length $2s$ by the other alternating word. Thus, if $J$ is a word of length $2s$ without equal adjacent letters, and which is not alternating, then $J$ is the only word of length $2s$ representing $g_J$. With $C=(i,j,i,j,\ldots)$ and $D=(j,i,j,i,\ldots)$, the above observation gives $u_{CJ}=u_{DJ}$ for such $J$, and by multiplying on the left by $u_{ij_1}$, and using $u_{ij_1}u_{jj_1}=0$, we obtain $p_{ij_1}u_{C_2j_2}\ldots u_{C_{2s}j_{2s}}=0$.

Now fix $a,b,c$ pairwise distinct, and consider the words $J=(a,b,c,t_4,\ldots,t_{2s})$, which are not alternating. If $J$ has 2 equal adjacent letters $t_{r-1}=t_r$, then $u_{CJ}$ contains the product $u_{C_{r-1}t_r}u_{C_rt_r}=0$, because $C_{r-1}\neq C_r$. Thus, with $M_t=u_{C_4t_4}\ldots u_{C_{2s}t_{2s}}$, we have $p_{ia}u_{jb}u_{ic}M_t=0$ for any $t$. But by using $\sum_xu_{yx}^2=1$ several times we obtain $\sum_tM_tM_t^*=1$, and so $p_{ia}u_{jb}u_{ic}=0$. By multiplying on the right by $u_{ic}$ we obtain $p_{ia}u_{jb}p_{ic}=0$, and Lemma~\ref{criterion} gives the result.
\end{proof}

In terms of tensor categories, the above proof uses products of $5$ coordinates. In agreement with this, for $N=3$ the program categories.py, which generates the intertwiners of $G^+(\widehat\Gamma)$ between the first $4$ tensor powers of $u$, starting from the vectors $\xi_k$ and from the noncrossing partitions, and checks whether the map associated to the crossing partition generating $H_N^{[\infty]}$ appears, finds it for $\mathbb Z_2^{\circ3}$, where the intertwiner space at level $3$ has dimension $16$, as for $H_3^*$, does not find it for $\mathbb Z_2^{*3}$, where this dimension is $12$, as for $H_3^+$, and does not find it either for $C_3^2$ at this level, the above proof indicating that higher levels are involved. We will see in Section~\ref{crossing} that the same method, applied with relations of length $30$, works for the path cubes.

\section{Isometries of the spheres}\label{spheres}

We compute now the full quantum isometry groups of the spheres $S^{N-1}_\Gamma$. We first need to know the linear relations between the monomials on these spheres. We use the notations $x_I=x_{i_1}\ldots x_{i_k}$ and $e_I=e_{i_1}\otimes\ldots\otimes e_{i_k}$, and we call content of $I$ the function $c(I)$ given by $c(I)_a=\#\{r|i_r=a\}$. We have:

\begin{lem}\label{sphere-relations}
Let $\Gamma$ be a symmetric reflection group. The linear relations $\sum_Ic_Ix_I=0$ on $S^{N-1}_\Gamma$, between the monomials of a given degree $k$, are spanned by the relations $x_I=x_J$, with $I,J$ having the same content, and with $g_I=g_J$.
\end{lem}

\begin{proof}
These relations hold on the sphere, by definition. Conversely, for any $t\in S^{N-1}_\mathbb R$ the elements $x_a=t_ag_a$ of $C^*(\Gamma)$ are self-adjoint, satisfy $\sum_ax_a^2=1$, and satisfy the relations defining the sphere, because both sides of such a relation get multiplied by the same monomial in the variables $t_a$. Thus a relation $\sum_Ic_Ix_I=0$ gives $\sum_Ic_It^{c(I)}g_I=0$, where $t^{c(I)}=\prod_at_a^{c(I)_a}$. By linear independence of the group elements, for any $\gamma\in\Gamma$ we obtain $\sum_{g_I=\gamma}c_It^{c(I)}=0$, for any $t\in S^{N-1}_\mathbb R$. But the distinct monomials of degree $k$ are linearly independent on the real sphere, a homogeneous polynomial vanishing on the sphere being zero. Thus for any $\gamma$ and any content $\alpha$ we have $\sum_{g_I=\gamma,c(I)=\alpha}c_I=0$, and so our relation is a combination of differences $x_I-x_J$ as in the statement.
\end{proof}

We call $\Gamma$ classical when $\Gamma=\mathbb Z_2^N$, and half-commutative when the relations $g_ag_bg_c=g_cg_bg_a$ hold, that is, when $\Gamma$ is a quotient of $\mathbb Z_2^{\circ N}$. In degree $3$, the above relations are as follows:

\begin{lem}\label{degree-three}
Let $\Gamma$ be a uniform reflection group, which is not classical. Among the words of length $3$ having the same content, the only equalities $g_I=g_J$ with $I\neq J$ are $g_ag_ag_b=g_bg_ag_a$ with $a\neq b$, and, in the half-commutative case, $g_ag_bg_c=g_cg_bg_a$ with $a,b,c$ distinct.
\end{lem}

\begin{proof}
Since $\Gamma$ is symmetric and not classical, no 2 distinct generators commute. For the content $aab$, with $a\neq b$, we have the words $aab,aba,baa$, with $g_ag_ag_b=g_bg_ag_a=g_b$, while $g_ag_bg_a=g_b$ would imply that $g_a,g_b$ commute. For distinct $a,b,c$, by symmetry we can assume that one of the words is $abc$. An equality with $acb$ or $bac$ gives the commutation of 2 generators. An equality with $bca$ or $cab$ gives, by uniformity, after identifying 2 letters, a relation of type $g_ag_bg_a=g_b$, and so the commutation of $g_a,g_b$. The remaining possibility is $g_ag_bg_c=g_cg_bg_a$, and by symmetry, if this holds for some distinct $a,b,c$, it holds for all of them.
\end{proof}

We can now compute the quantum isometry groups of the spheres, in the case where $\Gamma$ is not half-commutative, by using a partial trace argument in degree $3$:

\begin{thm}\label{sphere-generic}
Let $\Gamma$ be a uniform reflection group, which is neither classical, nor half-commutative, and assume $N\geq3$. Then $G^+(S^{N-1}_\Gamma)=H_N^\Gamma$.
\end{thm}

\begin{proof}
Let $G=G^+(S^{N-1}_\Gamma)$. By Lemmas~\ref{sphere-relations} and~\ref{degree-three}, the space $K\subset(\mathbb C^N)^{\otimes3}$ of linear relations of degree $3$ has as orthogonal basis the vectors $e_{aab}-e_{baa}$, with $a\neq b$. With $X_I=\sum_Ju_{IJ}\otimes x_J$, where $u_{IJ}=u_{i_1j_1}u_{i_2j_2}u_{i_3j_3}$, we have $\sum_Ic_IX_I=\sum_J(c^tu^{\otimes3})_J\otimes x_J$, and so the action condition states that the row vectors $c^tu^{\otimes3}$ with $c\in K$ have their coordinates in $K$. Thus $K$ is invariant under $u^{\otimes3}$, and this being a unitary corepresentation, the orthogonal projection $Q$ onto $K$ is an intertwiner. Now let us compute the partial trace of $Q$ over the first leg. The cross terms disappear, because $a\neq b$, and we obtain:
\[
 (Tr\otimes id\otimes id)(Q)=\frac{1}{2}\left(\sum_{a\neq b}e_{ab}e_{ab}^*+(N-1)\sum_ae_{aa}e_{aa}^*\right)=\frac{1}{2}\big(1+(N-2)D\big).
\]

Here $D$ is the projection onto the span of the vectors $e_{aa}$. The partial traces of intertwiners being intertwiners, $D$ is an intertwiner of $u^{\otimes2}$ for $N\geq3$, and so $G\subset H_N^+$, see \cite{bbc}. Thus $X_i^2=\sum_ap_{ia}\otimes x_a^2$. On the sphere we have $x_a^2x_b=x_bx_a^2$, and so the relation $[X_i^2,X_j]=0$ reads $\sum_{ab}[p_{ia},u_{jb}]\otimes x_a^2x_b=0$. The monomials $x_a^2x_b$ having distinct contents, they are linearly independent by Lemma~\ref{sphere-relations}, and we obtain $[p_{ia},u_{jb}]=0$. Thus the squares are central, and by Lemma~\ref{criterion} and Theorem~\ref{main} we obtain $G=H^+(S^{N-1}_\Gamma)=H_N^\Gamma$.
\end{proof}

In the half-commutative case, the first step is similar. With $O_N^*$ being the half-liberated orthogonal group from \cite{bgo}, given by the relations $u_{ia}u_{jb}u_{kc}=u_{kc}u_{jb}u_{ia}$, we have:

\begin{lem}\label{half-flip}
Let $\Gamma$ be a uniform reflection group, which is half-commutative and not classical. Then $G^+(S^{N-1}_\Gamma)\subset O_N^*$, with equality when $\Gamma=\mathbb Z_2^{\circ N}$.
\end{lem}

\begin{proof}
By Lemmas~\ref{sphere-relations} and~\ref{degree-three}, the space of relations of degree $3$ is spanned by the vectors $e_I-e_{\bar I}$, with $\bar I=(i_3,i_2,i_1)$, so it is the negative eigenspace of the flip $F$ of the legs $1$ and $3$. As in the proof of Theorem~\ref{sphere-generic}, the projection $(1-F)/2$ is an intertwiner, so $F$ is an intertwiner of $u^{\otimes3}$, and this means $G\subset O_N^*$. For $\Gamma=\mathbb Z_2^{\circ N}$, 2 words of the same length represent the same element precisely when they have the same letters at the odd positions, and at the even positions, counted with multiplicities, as one can see in the affine model from the proof of Theorem~\ref{families}. Since the half-commutation relations allow to permute the letters at the odd positions, and at the even positions, the sphere is the half-liberated sphere, whose quantum isometry group is $O_N^*$, see \cite{bgo}.
\end{proof}

In the remaining half-commutative cases, we will use the following models, with $\mathbb Z_m$ denoting the group of $m$-th roots of unity, and with the content of a multi-index being refined into $d(I)_a=\#\{r\text{ odd}|i_r=a\}-\#\{r\text{ even}|i_r=a\}$:

\begin{lem}\label{half-models}
Let $\Gamma$ be a uniform reflection group, which is half-commutative, not classical, and different from $\mathbb Z_2^{\circ N}$. Then the elements $g_ag_b$ with $a\neq b$ have a common finite order $m=2h$, with $h\geq2$, and for $z\in\mathbb C^N$ with $|z|=1$, the following conditions are equivalent:
\begin{enumerate}
\item The matrices $x_a=\begin{pmatrix}0&z_a\\ \bar z_a&0\end{pmatrix}$ satisfy the relations of $S^{N-1}_\Gamma$.

\item The phases $z_a\bar z_b/|z_az_b|$, with $z_a,z_b\neq0$, belong to $\mathbb Z_m$.
\end{enumerate}
\end{lem}

\begin{proof}
The order $m$ of $g_ag_b$ does not depend on $a\neq b$, by symmetry, it is even, as one can see in $\mathbb Z_2^N$, and $m\neq2$, because $\Gamma$ is not classical. By uniformity, the relabeling $a\to2$, and $b\to1$ for $b\neq a$, maps $\Gamma$ onto the dihedral group generated by $g_1,g_2$. With $r=g_2g_1$, of order $m$, we have $g_2=rg_1$ and $g_1rg_1=r^{-1}$, so a word $I$ of length $k$ is mapped to $r^{d(I)_a}g_1^k$. Thus $g_I=g_J$ with $|I|=|J|$ implies $d(I)_a=d(J)_a$ modulo $m$, for any $a$. If $m$ were infinite, we would obtain $d(I)=d(J)$ for any such relation, and since any relation can be written with words of the same length, by adding pairs of equal letters, we would obtain $\Gamma=\mathbb Z_2^{\circ N}$, by the proof of Lemma~\ref{half-flip}. Thus $m$ is finite.

Now with $z_a=\rho_a\omega_a$, where $\rho_a\geq0$ and $|\omega_a|=1$, the products $x_I$ have as nonzero entries $\rho^{c(I)}\omega^{d(I)}$ and its conjugate, with the usual multi-index notation. Thus, if (2) holds, after multiplying $z$ by a global phase, which conjugates the matrices $x_a$ by a diagonal unitary, we can assume $\omega_a\in\mathbb Z_m$, and then the relations of the sphere hold, by the above congruences. Conversely, the relation $(g_ag_b)^h=(g_bg_a)^h$ has the same content on both sides, and in our model it gives $(z_a\bar z_b)^h=(z_b\bar z_a)^h$, which is equivalent to (2).
\end{proof}

In projective terms, condition (2) states that the point $[z]\in\mathbb CP^{N-1}$ belongs to a twisted real form $R_D=D\cdot\mathbb RP^{N-1}$, with $D$ diagonal, with entries in $\mathbb Z_m$. With this, we have:

\begin{prop}\label{half-monomial}
Under the assumptions of Lemma~\ref{half-models}, we have $G^+(S^{N-1}_\Gamma)\subset H_N^+$.
\end{prop}

\begin{proof}
Let $G=G^+(S^{N-1}_\Gamma)$. By Lemma~\ref{half-flip} the entries of $u$ half-commute, so the $C^*$-algebra $A$ generated by the products $u_\alpha u_\beta$, with $\alpha,\beta$ double indices, is commutative, because $u_\alpha u_\beta u_\gamma u_\delta=u_\alpha u_\delta u_\gamma u_\beta=u_\gamma u_\delta u_\alpha u_\beta$. Let $\chi$ be a character of $A$, and set $M_{\alpha\beta}=\chi(u_\alpha u_\beta)$. The matrix $(u_\alpha u_\beta)_{\alpha\beta}=(u_\alpha^*u_\beta)_{\alpha\beta}$ being positive, so is $M$, and since $M_{\alpha\beta}M_{\gamma\delta}=\chi(u_\alpha u_\delta u_\gamma u_\beta)=M_{\alpha\delta}M_{\gamma\beta}$, the matrix $M$ has rank one, $M_{\alpha\beta}=v_\alpha\bar v_\beta$. Since $\sum_au_{ia}u_{ja}=\delta_{ij}$, the matrix $V=(v_{ia})$ is unitary.

Now let $z$ be as in Lemma~\ref{half-models}, and apply to the relation $(X_iX_j)^h=(X_jX_i)^h$ the corresponding representation of $C(S^{N-1}_\Gamma)$, followed by the upper left corner, and by $\chi$. The products of an even number of matrices $x_a$ being diagonal, the upper left corner is multiplicative on them, and since $X_iX_j=\sum_{ab}u_{ia}u_{jb}\otimes x_ax_b$, we obtain $((Vz)_i\overline{(Vz)_j})^h=((Vz)_j\overline{(Vz)_i})^h$. Thus $Vz$ satisfies condition (2) as well, and so $V$ maps the union $U$ of the twisted real forms into itself.

We claim that $V$ permutes the twisted real forms. Fix $D$. For each $D'$, the set of vectors $r\in\mathbb R^N$ such that $y=D'^*VDr$ is real up to a phase is the real algebraic set given by the vanishing of the polynomials $\Im(y_i\bar y_j)$, and these finitely many sets cover $\mathbb R^N$. Thus one of them is $\mathbb R^N$, so the columns of $D'^*VD$ are real up to phases, and by considering the sums of 2 columns, these phases agree up to sign. Thus $V$ maps $R_D$ onto $R_{D'}$, and $V$ being invertible, we obtain a permutation of the twisted real forms.

Now observe that a point of $U$ with $b$ nonzero coordinates belongs to exactly $h^{N-b}$ twisted real forms, because on its support the phases of $D$ are determined up to sign, modulo a global phase, while outside the support they are arbitrary. Since $h\geq2$, the coordinate axes are the points of $U$ belonging to the maximal number of forms, so $V$ maps them to themselves, and $V$ is monomial. Thus $\chi(u_{ia}u_{ib})=v_{ia}\bar v_{ib}=0$ for $a\neq b$, and since this holds for any character $\chi$ of $A$, we obtain $u_{ia}u_{ib}=0$ for $a\neq b$. By applying the antipode, the same holds on the columns, and so $G\subset H_N^+$.
\end{proof}

We can now state and prove our main result regarding the spheres:

\begin{thm}\label{sphere-half}
Let $\Gamma$ be a uniform reflection group, with $N\geq3$. Then $G^+(S^{N-1}_\Gamma)$ is $O_N$ for $\Gamma=\mathbb Z_2^N$, it is $O_N^*$ for $\Gamma=\mathbb Z_2^{\circ N}$, and it is $H_N^\Gamma$ otherwise.
\end{thm}

\begin{proof}
The classical case is from Proposition~\ref{exceptions}, and the case $\Gamma=\mathbb Z_2^{\circ N}$ is from Lemma~\ref{half-flip}. When $\Gamma$ is not half-commutative, we can use Theorem~\ref{sphere-generic}. In the remaining case, Proposition~\ref{half-monomial} gives $G\subset H_N^+$, and the half-commutation relations $u_{ia}u_{ia}u_{jb}=u_{jb}u_{ia}u_{ia}$ show that the squares are central. Thus $G\subset H_N^{[\infty]}$, and Theorem~\ref{main} gives $G=H_N^\Gamma$.
\end{proof}

This proves Theorem~\ref{intro-spheres}, and answers the corresponding question from \cite[Section 6]{dup}. In particular, for $\Gamma$ uniform, not classical and not half-commutative, the full quantum isometry group of the sphere is easy, and coincides with the quantum reflection group. We will see in the next section that the cubes behave differently.

\section{Shortest relations and easiness}\label{shortest}

We discuss now the full quantum isometry groups of the cubes. We know from Theorem~\ref{easy-reduction} that $G=G^+(\widehat\Gamma)$ is contained in $H_N^+$ when $\Gamma$ is not classical, and by Lemma~\ref{criterion} and Theorem~\ref{main}, we have $G=H_N^\Gamma$ precisely when $u_{ix}u_{jy}u_{iz}=0$ for $i\neq j$ and $x,y,z$ distinct. We call relator a nonempty word without equal adjacent letters, representing $1$ in $\Gamma$. Given a symmetric $\Gamma$ with $N\geq3$, whose shortest relators have length $s$, we denote by $A$, respectively $B$, the number of relators of length $s$ starting with $aba$, respectively $abc$, with $a,b,c$ distinct, which by symmetry do not depend on $a,b,c$. We have:

\begin{thm}\label{counting}
Let $\Gamma$ be a symmetric reflection group, not classical, with $N\geq3$, and with shortest relators of length $s\geq8$. If $A\neq B$, then $G^+(\widehat\Gamma)=H_N^\Gamma$.
\end{thm}

\begin{proof}
Let $G=G^+(\widehat\Gamma)$, and let $R$ be the set of relators of length $s$. The vector $\xi_s$ from Proposition~\ref{identification} is fixed by $u^{\otimes s}$, and since $G\subset H_N^+$, the projection $D$ onto the span of the vectors $e_a\otimes e_a$ is an intertwiner of $u^{\otimes2}$. By applying $1-D$ to the legs $r,r+1$, for $r=1,\ldots,s-1$, we obtain that the indicator vector $\chi_R=\sum_{w\in R}e_w$ is fixed by $u^{\otimes s}$. By Frobenius reciprocity, we obtain an intertwiner $T$ from $u^{\otimes s-3}$ to $u^{\otimes3}$, given by $T_{IJ}=\chi_R(I\bar J)$, with $\bar J$ being the reversed word, and so an intertwiner $TT^*$ of $u^{\otimes3}$, given by:
\[
 (TT^*)_{II'}=\#\Big\{J\Big|I\bar J\in R,I'\bar J\in R\Big\}.
\]

If $I\neq I'$ and $I\bar J,I'\bar J\in R$, then $g_I=g_{I'}$, and the free reduction of $II'^{-1}$ is a relator of length at most $6<s$, which is impossible. Thus $TT^*$ is diagonal, with value at $I$ the number of relators of length $s$ starting with $I$, which is $A$, $B$ or $0$, according to $I$ being of type $aba$, $abc$, or having equal adjacent letters. With $E_{aba}$ and $E_{abc}$ being the corresponding diagonal projections, we have $TT^*=AE_{aba}+BE_{abc}$, and $E_{aba}+E_{abc}=((1-D)\otimes1)(1\otimes(1-D))$ is an intertwiner. Thus, when $A\neq B$, the projection $E_{aba}$ is an intertwiner. But the entries of type $(aba,abc)$ of the equality $E_{aba}u^{\otimes3}=u^{\otimes3}E_{aba}$ give $u_{ix}u_{jy}u_{iz}=0$ for $i\neq j$ and $x,y,z$ distinct, and we obtain the result.
\end{proof}

We will see in Section~\ref{crossing} that this criterion applies to the reflection groups coming from crossing distances. For uniform reflection groups, by putting together this result and the results from Section~\ref{rigidity}, we obtain:

\begin{thm}\label{cubes-summary}
Let $\Gamma$ be a uniform reflection group, with $N\geq3$. Then $G^+(\widehat\Gamma)=H_N^\Gamma$, in the following cases:
\begin{enumerate}
\item $\Gamma=\mathbb Z_2^{\circ N}$.

\item $\Gamma=C_N^s$, with $s\geq2$.

\item The shortest relators of $\Gamma$ have length $s\geq8$, and $A\neq B$.
\end{enumerate}
\end{thm}

\begin{proof}
This follows indeed from Theorem~\ref{families} and Theorem~\ref{counting}, the uniform reflection groups being symmetric, and the groups in (3) being not classical.
\end{proof}

This proves Theorem~\ref{intro-cubes}. However, the equality $G^+(\widehat\Gamma)=H_N^\Gamma$ does not hold in general, as shown by the following example. Let $\tau_i\in S_3$ be the transposition fixing $i$, and consider the morphism $\rho:\mathbb Z_2^{*3}\to S_3$ given by $\rho(g_i)=\tau_i$. We have:

\begin{thm}\label{counterexample}
Let $L=\ker\rho$, and let $\Gamma=\mathbb Z_2^{*3}/[L,L]$. Then $\Gamma$ is a uniform reflection group, and $G^+(\widehat\Gamma)\not\subset H_3^{[\infty]}$. In particular, $G^+(\widehat\Gamma)$ is not easy, and $H_3^\Gamma\subsetneq G^+(\widehat\Gamma)$.
\end{thm}

\begin{proof}
Let $P=\mathbb Z_2^{*3}$ and $K=[L,L]$. Since a relabeling $\sigma\in S_3$ of the generators conjugates $\rho$, the subgroups $L,K$ are invariant under it. Also, $K\subset[P,P]$, so $\Gamma\to\mathbb Z_2^3$. A relabeling which is not bijective has image in a subgroup generated by 2 letters, isomorphic to $D_\infty$. The words in $L$ having even length, by considering the signature of $\rho$, their images lie in the even part of $D_\infty$, which is abelian, so $K$ is killed. Thus the relations of $\Gamma$ are preserved by all the relabelings. For the version with infinitely many generators, divide $\mathbb Z_2^{*\infty}$ by the intersection of the kernels of all the maps sending each letter to one of $g_1,g_2,g_3\in\Gamma$. This intersection is stable under the relabelings, and by the above its restriction to the first 3 letters is $K$, so $\Gamma$ is uniform. Also, $K\neq1$, because the commutator of $(g_1g_2)^3$ and $(g_1g_3)^3$ is nontrivial, so $\Gamma\neq\mathbb Z_2^{*3}$.

Next, for a word $w=i_1\ldots i_k$ set $\sigma_0=id$, $\sigma_r=\sigma_{r-1}\tau_{i_r}$, and $F(w)=\sigma_0(i_1)\sigma_1(i_2)\ldots\sigma_{k-1}(i_k)$. A double letter is mapped to a double letter, and restores the state, so $F$ is well-defined on $P$. We have $F(wz)=F(w)\cdot\rho(w)(F(z))$, with $\rho(w)$ acting by relabeling, and also $\rho(F(w))=\rho(w)^{-1}$, by induction, using $\tau_{\sigma(i)}=\sigma\tau_i\sigma^{-1}$. Thus $F$ restricts to a morphism $L\to L$, and so $F(K)\subset K$.

Now consider the matrix $U$ over $B(l^2(S_3))$ given by $U_{ij}e_\sigma=\delta_{\sigma(i),j}e_{\sigma\tau_i}$. Its entries are self-adjoint partial symmetries, whose squares are the projections onto the spans of the vectors $e_\sigma$ with $\sigma(i)=j$, and the distinct entries on each row, and on each column, have product $0$. Thus $U$ is orthogonal, and with $X_i=\sum_jU_{ij}\otimes g_j$, a direct computation gives, for any word $w$:
\[
 X_w(e_\sigma\otimes1)=e_{\sigma\rho(\bar w)}\otimes g_{\sigma(F(\bar w))}^{-1}.
\]

For $w\in K$ we have $\bar w=w^{-1}\in K$, so $\rho(\bar w)=1$ and $\sigma(F(\bar w))\in K$, and so $X_w=1$. Thus $g_i\to X_i$ defines a morphism, and we obtain a representation of $C(G^+(\widehat\Gamma))$, mapping $u\to U$. But $U_{11}^2$ does not commute with $U_{22}$, as one can see on $e_{id}$, so $G^+(\widehat\Gamma)\not\subset H_3^{[\infty]}$. The last assertion follows from Theorem~\ref{easy-reduction}.
\end{proof}

The Cayley graph of $S_3$ with respect to the transpositions is $K_{3,3}$, and $L$ is its fundamental group, so a word in $L$ belongs to $K$ precisely when its signed counts on the $9$ edges vanish. The program witness.py uses this description to check the above, and finds that the shortest relators of $\Gamma$ have length $12$, with $24$ of them, and $A=B=2$, in agreement with Theorem~\ref{counting}. Also, the word $g_1g_2g_3g_1g_2g_3$ is not trivial, so $\Gamma$ is not half-commutative, and by Theorem~\ref{sphere-generic} we have $G^+(S^2_\Gamma)=H_3^\Gamma$. This proves Theorem~\ref{intro-counter}: the cube and the sphere have the same quantum reflection group, but different full quantum isometry groups.

\section{Diamond spheres and isometries}\label{diamond}

We discuss now the easy quantum groups which are invisible to the diagonal tori, and the diamond spheres, whose quantum isometry groups were discussed in \cite[Section 6]{dup}. Following \cite{rwf}, consider, for any $k\in\mathbb N$, the following partition of $2k$ upper points and $2k$ lower points:
\[
 \pi_k=\ker\begin{pmatrix}1&\ldots&k&k&\ldots&1\\1&\ldots&k&k&\ldots&1\end{pmatrix}.
\]

Here is a picture of $\pi_2$ and $\pi_3$, with the upper points on top, and each block drawn as vertical strings joined by a horizontal bar:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.75cm,y=1.3cm,line width=1pt]
\foreach \off/\k in {0/2,6/3}{
\pgfmathtruncatemacro{\n}{2*\k}
\foreach \j in {1,...,\k}{
 \pgfmathtruncatemacro{\r}{\n+1-\j}
 \pgfmathsetmacro{\h}{0.15+0.7*(\j-1)/(\k)}
 \ifnum\j=1 \def\col{magenta}\else\ifnum\j=2 \def\col{blue}\else\def\col{brown}\fi\fi
 \draw[\col] (\off+\j,0)--(\off+\j,1) (\off+\r,0)--(\off+\r,1) (\off+\j,1-\h)--(\off+\r,1-\h);}
\foreach \j in {1,...,\n}{\fill (\off+\j,0) circle (2pt);\fill (\off+\j,1) circle (2pt);}
\node at (\off+\k+.5,-.35) {$\pi_{\k}$};}
\end{tikzpicture}
\caption{The partitions $\pi_2$ and $\pi_3$ generating the categories of $H_N^{\diamond2}$ and $H_N^{\diamond3}$. Each block has 4 legs, and the blocks are nested and crossing.}
\label{diamond-picture}
\end{figure}

The easy quantum group $H_N^{\diamond k}\subset H_N^+$ is obtained by imposing the condition that the associated map $T_{\pi_k}$ is an intertwiner of $u^{\otimes2k}$. We have $H_N^{\diamond1}=H_N^+$, and the series is decreasing, with all its terms containing $H_N^{[\infty]}$, the inclusions $H_N^{[\infty]}\subset H_N^{\diamond k}\subset H_N^+$ being proper at $k\geq2$ for $N$ big enough, see \cite{rwf}. Observe however that we have $H_3^{\diamond2}=H_3^+$, because the entries of a $3\times3$ magic matrix commute. Since $H_N^{[\infty]}$ and $O_N^+$ both have the free cube as diagonal torus, so do all these quantum groups. In order to describe them inside $H_N^+$, we use the notation $p_{ij}=u_{ij}^2$. These elements form a magic matrix, and we have $u_{ij}=u_{ij}p_{ij}=p_{ij}u_{ij}$, see \cite{bbc}.

\begin{lem}\label{diamond-relations}
A closed subgroup $G\subset H_N^+$ is contained in $H_N^{\diamond k}$ precisely when
\[
 u_{a_1j_1}\ldots u_{a_{k-1}j_{k-1}}\,p_{a_kj_k}\,u_{a_{k-1}l_{k-1}}\ldots u_{a_1l_1}=0
\]
whenever $(j_1,\ldots,j_{k-1})\neq(l_1,\ldots,l_{k-1})$, together with the same relations for the transposed matrix $u^t$. In particular, $H_N^{\diamond2}$ is the subgroup of $H_N^+$ obtained by assuming that the squares $p_{ij}$ commute.
\end{lem}

\begin{proof}
The map $T_{\pi_k}$ is the projection onto the span of the basis vectors $e_I$ with $I$ palindromic, of the form $i_1\ldots i_ki_k\ldots i_1$. Thus it commutes with $u^{\otimes2k}$ precisely when the coefficients $u_{i_1j_1}\ldots u_{i_{2k}j_{2k}}$ vanish when exactly one of the multi-indices $i,j$ is palindromic. With $i$ palindromic, the 2 middle factors are $u_{i_kj_k}u_{i_kj_{k+1}}$, which vanishes in $H_N^+$ unless $j_k=j_{k+1}$, in which case it equals $p_{i_kj_k}$, and this gives the relations in the statement. The case where $j$ is palindromic gives the transposed relations.

At $k=2$ the relations read $u_{ac}p_{bd}u_{ae}=0$ for $c\neq e$. By multiplying by $u_{ac}$ on the left and by $u_{ae}$ on the right we obtain $p_{ac}p_{bd}p_{ae}=0$, and by summing over $e\neq c$ we obtain $p_{ac}p_{bd}=p_{ac}p_{bd}p_{ac}$. By taking adjoints, $p_{ac}$ and $p_{bd}$ commute. Conversely, if the squares commute, then $u_{ac}p_{bd}u_{ae}=u_{ac}p_{bd}p_{ac}p_{ae}u_{ae}=0$ for $c\neq e$, and the same holds on the columns.
\end{proof}

By the same argument, see also \cite[Proposition 6.2]{rwf}, inside $H_N^{\diamond k-1}$, the relations of $H_N^{\diamond k}$ state that the elements obtained from a square $p_{a_kj_k}$ by successive conjugations $x\to u_{aj}xu_{aj}$, with $k-2$ such conjugations, commute with the squares. For instance $H_N^{\diamond3}$ is obtained from $H_N^{\diamond2}$ by imposing the relations $[u_{aj}p_{bm}u_{aj},p_{cn}]=0$. This suggests the following definition:

\begin{defn}
The diamond sphere $S^{N-1}_{\diamond k}\subset S^{N-1}_{\mathbb R,+}$, with $k\geq2$, is obtained by imposing the relations
\[
 [x_{a_1}\ldots x_{a_{k-2}}x_b^2x_{a_{k-2}}\ldots x_{a_1},x_c^2]=0
\]
for any indices $a_1,\ldots,a_{k-2},b,c$. Thus $S^{N-1}_{\diamond2}$ is given by the relations $[x_b^2,x_c^2]=0$.
\end{defn}

By summing the relations of $S^{N-1}_{\diamond k}$ over $b$, and using $\sum_bx_b^2=1$, we obtain those of $S^{N-1}_{\diamond k-1}$. Thus the diamond spheres are decreasing, and the squares $x_i^2$ commute on all of them. The sphere with central squares, $S^{N-1}_{\mathbb Z_2^{*N}}$ from Section~\ref{cubes}, is contained in all these spheres, and so is the classical sphere. Our first result shows that the diagonal tori and the quantum reflection groups cannot distinguish the diamond spheres:

\begin{prop}\label{diamond-reflection}
The diamond spheres are monomial spheres, with $\Gamma_X=\mathbb Z_2^{*N}$. Thus the diagonal torus of $G^+(S^{N-1}_{\diamond k})$ is the free cube, and the quantum reflection group is $H^+(S^{N-1}_{\diamond k})=H_N^{[\infty]}$.
\end{prop}

\begin{proof}
The relations of $S^{N-1}_{\diamond k}$ are monomial, of the form $x_wx_cx_c=x_cx_cx_w$, with $w=a_1\ldots a_{k-2}bba_{k-2}\ldots a_1$, and in $\mathbb Z_2^{*N}$ we have $g_w=1$, so these relations hold for free reflections. Thus $\Gamma_X=\mathbb Z_2^{*N}$, and Theorem~\ref{monomial} gives the assertion about the torus. Regarding the quantum reflection group, the action of $H_N^{[\infty]}$ is given, as in the proof of Theorem~\ref{acts}, by $X_i=\sum_\sigma g_i\otimes\delta_\sigma\otimes x_{\sigma^{-1}(i)}$. The element $X_w$ is then of the form $\sum_\sigma1\otimes\delta_\sigma\otimes x_{\sigma^{-1}(w)}$, because $g_w=1$, and the defining relations are preserved. Thus $H_N^{[\infty]}\subset H^+(S^{N-1}_{\diamond k})$, and Theorem~\ref{semidirect} gives equality, the torus being free.
\end{proof}

Thus, in order to see the diamond spheres, we must look at the full quantum isometry groups. Let us first work inside $H_N^+$, where the computation is simple:

\begin{thm}\label{diamond-two}
We have $G^+(S^{N-1}_{\diamond2})\cap H_N^+=H_N^{\diamond2}$, which is the subgroup of $H_N^+$ given by the fact that the squares of the coordinates commute.
\end{thm}

\begin{proof}
Let $G\subset H_N^+$. Since the products of distinct entries on the same row vanish, we have $X_i^2=\sum_jp_{ij}\otimes y_j$, with $y_j=x_j^2$. In $C(S^{N-1}_{\diamond2})$ the elements $y_j$ commute, so the condition $[X_i^2,X_k^2]=0$, which is the only one to be checked, reads
\[
 \sum_{jl}[p_{ij},p_{kl}]\otimes y_jy_l=0.
\]

The monomials $y_jy_l$ with $j\leq l$ are linearly independent in $C(S^{N-1}_{\diamond2})$, because they are so on the classical sphere, as homogeneous polynomials of degree $4$. Thus $G$ acts precisely when $[p_{ij},p_{kl}]+[p_{il},p_{kj}]=0$, for any $i,j,k,l$. This is clear when the squares commute. Conversely, for $i\neq k$ and $j\neq l$, by multiplying on the left by $p_{ij}$, and by using $p_{ij}p_{il}=p_{ij}p_{kj}=0$, we obtain $p_{ij}p_{kl}=p_{ij}p_{kl}p_{ij}$, and so $p_{ij},p_{kl}$ commute. The other cases being trivial, we obtain the result, by Lemma~\ref{diamond-relations}.
\end{proof}

In order to remove the assumption $G\subset H_N^+$, we need to know the linear relations between the monomials of degree $4$ on the diamond spheres. We will use the following models, where $\Omega$ is a finite set, and $l^2(\Omega)$ has its standard basis:

\begin{prop}\label{models}
Let $t_1,\ldots,t_N:\Omega\to[0,1]$ with $\sum_it_i=1$, and let $v_1,\ldots,v_N$ be involutions of $\Omega$, with $t_i\circ v_i=t_i$. Then the operators $x_i=V_iM_i$ on $l^2(\Omega)$, with $V_i$ being the permutation of the basis given by $v_i$, and $M_i$ being the multiplication by $\sqrt{t_i}$, satisfy the relations of all the diamond spheres.
\end{prop}

\begin{proof}
Since $t_i\circ v_i=t_i$, the matrices $V_i$ and $M_i$ commute, so $x_i$ is self-adjoint, with $x_i^2=M_i^2$ being the multiplication by $t_i$. Thus $\sum_ix_i^2=1$. Also, for any diagonal matrix $D$, the matrix $x_iDx_i=V_iM_iDM_iV_i$ is diagonal. Thus the elements $x_{a_1}\ldots x_{a_{k-2}}x_b^2x_{a_{k-2}}\ldots x_{a_1}$ are diagonal, and commute with the squares $x_c^2$, which are diagonal too.
\end{proof}

We will use these models with $\Omega=T_R$, the ball of radius $R$ in the $N$-regular tree, formed by the words of length at most $R$ without equal adjacent letters, with root the empty word $o$. Let $v_i$ append the letter $i$ to a word, or delete it when the word ends with $i$, and fix the words of length $R$ not ending with $i$. These maps are involutions, and we can choose weights $t(w)$ in the open simplex, with $t_i(v_i(w))=t_i(w)$, by choosing $t(o)$ arbitrarily, and then, for $w=w'i$, by setting $t_i(w)=t_i(w')$, and choosing the other coordinates of $t(w)$ freely. We obtain in this way models $x_ie_w=\sqrt{t_i(w)}e_{v_i(w)}$ of all the diamond spheres, which we call tree models.

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=1.1,line width=.9pt,every node/.style={font=\small}]
\node[circle,fill=magenta,inner sep=1.6pt,label=below:{$o$}] (o) at (0,0) {};
\foreach \a/\i/\j/\k in {90/1/2/3,210/2/3/1,330/3/1/2}{
\node[circle,fill=magenta,inner sep=1.6pt] (n\i) at (\a:1.3) {};
\draw[magenta] (o)--(n\i) node[midway,fill=white,inner sep=1pt,text=black] {$\i$};
\node[circle,fill=blue,inner sep=1.4pt] (m\i\j) at (\a+28:2.6) {};
\node[circle,fill=blue,inner sep=1.4pt] (m\i\k) at (\a-28:2.6) {};
\draw[blue] (n\i)--(m\i\j) node[midway,fill=white,inner sep=1pt,text=black] {$\j$};
\draw[blue] (n\i)--(m\i\k) node[midway,fill=white,inner sep=1pt,text=black] {$\k$};
\node at (\a+28:3) {$\i\j$};
\node at (\a-28:3) {$\i\k$};
}
\end{tikzpicture}
\caption{The ball $T_2$ in the $3$-regular tree, with its vertices being the words of length at most $2$ without equal adjacent letters. In the tree models, the coordinate $x_i$ moves along the edges labeled $i$, with weights, and fixes the remaining endpoints.}
\label{tree-picture}
\end{figure}

In Figure~\ref{tree-picture} we have pictured the ball $T_2$, at $N=3$. Observe that for a multi-index $I$, the vector $x_Ie_o$ is a multiple of $e_w$, with $w$ being obtained by reading $I$ from right to left, and reducing. For multi-indices $I$ we use the notation $x_I=x_{i_1}\ldots x_{i_k}$, and $e_I=e_{i_1}\otimes\ldots\otimes e_{i_k}$. We have:

\begin{lem}\label{degree-four}
Let $N\geq3$ and $k\geq2$. The linear relations $\sum_Ic_Ix_I=0$ between the monomials of degree $4$ on $S^{N-1}_{\diamond k}$ are given by the vectors $c=\sum_Ic_Ie_I$ in the span $K$ of the following vectors, which come from $[x_a^2,x_c^2]=0$, and from $\sum_bx_b^2=1$:
\[
 e_{aacc}-e_{ccaa},\qquad \sum_b(e_{pqbb}-e_{pbbq}),\qquad \sum_b(e_{pbbq}-e_{bbpq})
\]
with $a,c$ and $p,q$ ranging over the indices, and with $b$ ranging over all the indices.
\end{lem}

\begin{proof}
Since the squares commute on $S^{N-1}_{\diamond k}$, these vectors give relations. Conversely, let $\sum_Ic_Ix_I=0$ be a relation, and apply it to $e_o$, in a tree model with $R\geq4$. Each vector $x_Ie_o$ is a positive multiple of $e_w$, with $w$ being the reduced word associated to $I$ as above, so the relation splits according to $w$, which has length $4$, $2$ or $0$.

If $w$ has length $4$, then $I$ is the only word reaching $w$, so $c_I=0$. If $w$ has length $2$, the words $I$ are of the form $abrr$, $arrb$, $rrab$, with $a\neq b$ fixed, and the values are, up to the common factor $\sqrt{t_b(o)t_a(b)}$, respectively $t_r(o)$, $t_r(b)$, $t_r(ba)$. We count the overlapping words $abbb$ and $aaab$ as being of type $arrb$, and we write $A_r,B_r,C_r$ for the coefficients. The coordinates of $t(ba)$ other than $t_a(ba)=t_a(b)$ can be varied freely, with fixed sum, so $C_r=\gamma$ is constant for $r\neq a$. Similarly, by varying $t(o)$ with $t_b(o)$ fixed, $A_r=\alpha$ is constant for $r\neq b$. We obtain $\alpha+\gamma+\sum_rB_r't_r(b)=0$, with $B_r'=B_r-\alpha\delta_{rb}-\gamma\delta_{ra}$, for any $t(b)$ in the open simplex, so $B'_r=\beta$ is constant, with $\alpha+\beta+\gamma=0$. Thus this part of $c$ is $\alpha\sum_re_{abrr}+\beta\sum_re_{arrb}+\gamma\sum_re_{rrab}$, which belongs to $K$.

If $w$ is empty, the words are $aacc$ and $abba$, with values $t_a(o)t_c(o)$ and $t_a(o)t_b(a)$. By varying $t(a)$ with $t_a(a)=t_a(o)$ fixed, the coefficient of $abba$ is constant for $b\neq a$, say equal to $\delta_a$, and by subtracting $\delta_a\sum_b(e_{abba}-e_{bbaa})\in K$, we can assume that only the words $aacc$ remain. We obtain then a quadratic form $\sum_{ac}c_{aacc}t_a(o)t_c(o)$ vanishing on the simplex, so its matrix is antisymmetric, and this part of $c$ is a combination of the vectors $e_{aacc}-e_{ccaa}$.
\end{proof}

Now let $S\subset K$ be the span of the relations coming from $\sum_bx_b^2=1$, and let $W\subset K$ be the space of vectors $\sum_{ac}A_{ac}e_{aacc}$, with $A$ antisymmetric, and with zero row sums. We have $K=S\oplus W$, orthogonal sum. Indeed, $W\subset K$, and $W\perp S$, because the vectors in $W$ have vanishing partial contractions $\sum_bc_{pqbb}$, $\sum_bc_{pbbq}$, $\sum_bc_{bbpq}$. Also, the vectors $e_{aacc}-e_{ccaa}$ are in $S+W$, because $\sum_{xy}(f_x-f_y)e_{xxyy}\in S$ for any function $f$. Here is now the key computation, where $\xi=\sum_ae_a\otimes e_a$:

\begin{prop}\label{partial-trace}
Let $Q$ be the orthogonal projection onto $W$, and let $D$ be the projection onto the span of the vectors $e_a\otimes e_a$. Then the partial trace of $Q$ over the first $2$ tensor factors is
\[
 (Tr\otimes Tr\otimes id\otimes id)(Q)=\frac{N-2}{2}\left(D-\frac{\xi\xi^*}{N}\right)
\]
as an operator on $\mathbb C^N\otimes\mathbb C^N$.
\end{prop}

\begin{proof}
The space $W$ is isometric to the space of antisymmetric matrices with zero row sums, and the orthogonal projection onto this latter space is $\pi(M)=A-(a1^t-1a^t)/N$, with $A=(M-M^t)/2$ and $a=A1$, where $1$ is the all-one vector. Thus $Q$ vanishes on the vectors $e_I$ with $I$ not of the form $xxyy$, and $Q(e_{xxyy})=\sum_{ac}\pi(E_{xy})_{ac}e_{aacc}$, where $E_{xy}$ are the matrix units. It follows that our partial trace vanishes on the vectors $e_p\otimes e_q$ with $p\neq q$, and maps $e_r\otimes e_r\to\sum_p\lambda_{pr}e_p\otimes e_p$, with:
\[
 \lambda_{pr}=\sum_a\pi(E_{ar})_{ap}=\sum_a\frac{\delta_{pr}-\delta_{ar}\delta_{ap}}{2}-\sum_a\frac{1-\delta_{ar}-\delta_{ap}+\delta_{pr}}{2N}=\frac{N-2}{2}\left(\delta_{pr}-\frac{1}{N}\right).
\]

But this is the matrix of the operator in the statement, and we are done.
\end{proof}

Here is a picture of this partial trace, with the first $2$ strands closed on the left:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.8cm,y=.8cm,line width=1pt]
\draw[magenta,fill=magenta!8] (0,0) rectangle (4,1.2);
\node at (2,.6) {$Q$};
\draw[rounded corners=6pt] (.5,1.2)--(.5,1.6)--(-.4,1.6)--(-.4,-.4)--(.5,-.4)--(.5,0);
\draw[rounded corners=6pt] (1.5,1.2)--(1.5,2)--(-.9,2)--(-.9,-.8)--(1.5,-.8)--(1.5,0);
\foreach \x in {2.5,3.5}{\draw (\x,1.2)--(\x,2.2);\draw (\x,0)--(\x,-1);}
\node at (7,.6) {$=\ \dfrac{N-2}{2}\Big(D-\dfrac{\xi\xi^*}{N}\Big)$};
\end{tikzpicture}
\caption{The partial trace of the projection onto $W$. Since $\xi\xi^*$ is an intertwiner of $O_N^+$, this partial trace produces the projection $D$, and so the $4$-block partition, as soon as $N\geq3$.}
\label{partial-trace-picture}
\end{figure}

We can now state and prove our main result regarding the first diamond sphere:

\begin{thm}\label{diamond-full}
For $N\geq3$ we have $G^+(S^{N-1}_{\diamond2})=H_N^{\diamond2}$.
\end{thm}

\begin{proof}
Let $G=G^+(S^{N-1}_{\diamond2})$. By Theorem~\ref{diamond-two}, it is enough to prove that $G\subset H_N^+$. With $X_i=\sum_ju_{ij}\otimes x_j$, we have $X_I=\sum_Ju_{IJ}\otimes x_J$, where $u_{IJ}=u_{i_1j_1}\ldots u_{i_4j_4}$. Thus, for a vector $c\in(\mathbb C^N)^{\otimes4}$, we have $\sum_Ic_IX_I=\sum_J(c^tu^{\otimes4})_J\otimes x_J$. By Lemma~\ref{degree-four}, the action condition, namely $\sum_Ic_IX_I=0$ for $c=e_{aacc}-e_{ccaa}$, states that these row vectors $c^tu^{\otimes4}$ have their coordinates in $K$. Since the relations in $S$ come from $\sum_ix_i^2=1$, which is preserved by $O_N^+$, the same holds for $c\in S$. Thus $K$ is invariant under $u^{\otimes4}$, and so is $S$. Since $u^{\otimes4}$ is a unitary corepresentation, the projections onto $K$ and $S$ are intertwiners, and so is their difference $Q$, which is the projection onto $W$.

The partial traces of the intertwiners of $u^{\otimes4}$ being intertwiners of $u^{\otimes2}$, Proposition~\ref{partial-trace} shows that $D-\xi\xi^*/N$ is an intertwiner of $u^{\otimes2}$, for $N\geq3$. Since $\xi\xi^*$ is an intertwiner, so is $D$. But $D=T_\pi$, with $\pi$ being the partition of $4$ points into a single block, and the subgroup of $O_N^+$ given by this intertwiner is $H_N^+$, see \cite{bbc}. Thus $G\subset H_N^+$, and we are done.
\end{proof}

At $N=2$ the factor $N-2$ vanishes, and indeed $S^1_{\diamond2}=S^1_{\mathbb R,+}$, because $x_2^2=1-x_1^2$ commutes with $x_1^2$, and the quantum isometry group is $O_2^+$. As an independent check, at $N=3$ the program diamond.py also computes the algebra generated by the projection onto $K$, its rotations, and the Temperley-Lieb maps, and finds the $4$-block partition.

In order to deal with the higher diamond spheres, we use the description of $H_N^{\diamond r}$ inside $H_N^{\diamond r-1}$ given after Lemma~\ref{diamond-relations}. For a product $V$ of entries of $u$, we set $W(V)=VV^*$, with $W(1)=1$. Then, inside $H_N^+$, the quantum group $H_N^{\diamond r}$ is given by the fact that the elements $W(V)$ commute with the squares $p_{ij}$, for any product $V$ of at most $r-1$ entries, and by applying the antipode, the same holds for the elements $V^*V$. We have:

\begin{lem}\label{diamond-step}
Let $N\geq3$ and $3\leq r\leq k$, and let $G\subset H_N^{\diamond r-1}$ be a closed subgroup acting on $S^{N-1}_{\diamond k}$. Then $G\subset H_N^{\diamond r}$.
\end{lem}

\begin{proof}
Let $d=r-2\geq1$. For rows $a_1,\ldots,a_d,b,c$ and columns $J=(j_1,\ldots,j_d)$ and $m,n$, set $U_J=u_{a_1j_1}\ldots u_{a_dj_d}$ and $C_{Jmn}=[W(U_Ju_{bm}),p_{cn}]$. Since $G\subset H_N^{\diamond r-1}$, Lemma~\ref{diamond-relations} shows that only the equal outward and return paths survive in the action, and since the diamond spheres are decreasing, the relation $[x_Jx_m^2x_{\bar J},x_n^2]=0$ holds on $S^{N-1}_{\diamond k}$, with $\bar J$ being the reversed word. Thus the action on the relations of level $r$ gives:
\[
 \sum_{J,m,n}C_{Jmn}\otimes x_Jx_m^2x_{\bar J}x_n^2=0.
\]

Assume first that $Jm$ has 2 equal adjacent letters. If the corresponding rows differ, $U_Ju_{bm}=0$. Otherwise $U_Ju_{bm}=ZvvT$ with $v$ an entry of $u$, and we have $W(ZvvT)=W(Zv)W(ZT)$. Indeed, $v^2$ commutes with $TT^*$ and $Z^*Z$, these products being shorter, $v^4=v^2$, and $ZZ^*Z=Z$, because the products of entries are partial isometries: if $Z'^*Z'$ is a projection commuting with $w^2$, then $(wZ'^*Z'w)^2=w^3Z'^*Z'w=wZ'^*Z'w$. Since $W(Zv)$ and $W(ZT)$ commute with the squares, we obtain $C_{Jmn}=0$.

Assume now that $Jm$ has no equal adjacent letters. Apply a linear form $\psi$ on $C(G)$, and evaluate at $e_o$, in a tree model with $R\geq d+1$. Only the words $J$ without equal adjacent letters remain, and for them $x_Jx_m^2x_{\bar J}x_n^2e_o=L_Jt_m(J)t_n(o)e_o$, with $L_J=\prod_ht_{j_h}(j_1\ldots j_{h-1})>0$, coming from the path from $o$ to the vertex $J$, and back. The coordinates of $t(J)$ other than $t_{j_d}(J)$ only appear in the terms involving $J$, and can be varied freely, by adjusting the weights of the descendants. By varying $t_m(J)$ against $t_{m'}(J)$, with $m,m'\neq j_d$, we obtain $\sum_n\psi(C_{Jmn}-C_{Jm'n})t_n(o)=0$, and since $t(o)$ is arbitrary in the open simplex, $C_{Jmn}=C_{Jm'n}$. Thus $C_{Jmn}=D_{Jn}$ for $m\neq j_d$. But $C_{Jj_dn}=0$ by the first case, and $\sum_mC_{Jmn}=[W(U_J),p_{cn}]=0$. Thus $(N-1)D_{Jn}=0$, so $C=0$, which gives $G\subset H_N^{\diamond r}$.
\end{proof}

We can now state and prove our main result regarding the diamond spheres:

\begin{thm}\label{diamond-all}
For any $N\geq3$ and $k\geq2$ we have $G^+(S^{N-1}_{\diamond k})=H_N^{\diamond k}$.
\end{thm}

\begin{proof}
Let $G=G^+(S^{N-1}_{\diamond k})$. Inside $H_N^{\diamond k-1}$, the elements obtained from $X_b^2$ by $k-2$ successive conjugations $Y\to X_aYX_a$ reduce, by Lemma~\ref{diamond-relations}, to sums of elements $W(V)$, tensored with the corresponding monomials, and the relations of $H_N^{\diamond k}$ give $H_N^{\diamond k}\subset G$. Conversely, since the squares commute on $S^{N-1}_{\diamond k}$, and Lemma~\ref{degree-four} applies, the proofs of Theorems~\ref{diamond-full} and~\ref{diamond-two} give $G\subset H_N^{\diamond2}$. Finally, Lemma~\ref{diamond-step}, applied with $r=3,\ldots,k$, gives $G\subset H_N^{\diamond k}$.
\end{proof}

This proves Theorem~\ref{intro-diamond}. As a numerical check, the program diamond.py uses random models as in Proposition~\ref{models}, and finds that the monomials of degree $4$ span spaces of dimensions $63=81-18$ at $N=3$ and $222=256-34$ at $N=4$, with $18$ and $34$ being the dimensions of $K$, in agreement with Lemma~\ref{degree-four}, and also checks Proposition~\ref{partial-trace}.

\section{Reflections at crossing distances}\label{crossing}

We discuss now a large class of examples, coming from \cite{cd}. Let $D\subset\mathbb N_0$ be a nonempty additive semigroup. When $0\in D$, consider the group $W_D$ generated by reflections $s_i$ with $i\in\mathbb Z$, with the relations $s_is_j=s_js_i$ when $|i-j|\in D$. When $0\notin D$, use instead 2 reflections $s_i,s_i'$ at each integer $i$, with the same rule for reflections at different integers. When $1\in D$, keep only the reflections at $0$. We denote by $t\in\{1,2\}$ the number of reflections at each integer.

\begin{defn}
The group $D'[N]=\langle g_1,\ldots,g_N\rangle$ is the quotient of $\mathbb Z_2^{*N}$ by the relations which hold for commuting signs, and for any choice $g_i\to r_i$ of standard reflections of $W_D$.
\end{defn}

As shown in \cite{cd}, these groups are uniform reflection groups, and the corresponding easy quantum groups $H_N^{D'}$ are the reflection partners of the unitary easy quantum groups $U_N^D$ from \cite{mw}. Here is a picture of the reflections, for the path $D_*=\{0,2,3,\ldots\}$:

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small]
\begin{scope}
\draw[line width=.7pt] (-2.4,0)--(2.4,0);
\foreach \j in {-2,...,2}{\fill (\j,0) circle (2.2pt);\node[below=4pt] at (\j,0) {$s_{\j}$};}
\foreach \j in {-2,...,1}\draw[magenta,line width=1.6pt] (\j,0)--(\j+1,0);
\node at (-2.75,0) {$\cdots$};\node at (2.75,0) {$\cdots$};
\node at (0,.8) {Neighbors are free, the others commute};
\end{scope}
\begin{scope}[shift={(6.3,-.15)}]
\coordinate (A) at (0,-.48);\coordinate (B) at (2.2,.87);\coordinate (C) at (4.4,-.48);
\foreach \a/\b in {A/B,B/C,C/A}{
  \draw (\a)--(\b);
  \foreach \j in {1,...,9}{\path (\a) -- (\b) coordinate[pos={\j/10}] (dot);\fill (dot) circle(.75pt);}}
\foreach \a in {A,B,C}\fill[magenta] (\a) circle (2.3pt);
\node[above left,inner sep=1.5pt] at (1.1,.24) {$u$};
\node[above right,inner sep=1.5pt] at (3.3,.24) {$\sigma(u)$};
\node[below] at (2.2,-.48) {$\sigma^2(u)$};
\end{scope}
\end{tikzpicture}
\caption{The reflections for the path $D_*$, and the relation of length $30$ for $D_*'[3]$, as a closed walk of length $30$ on the Cayley graph, with each side representing $10$ steps.}
\label{path-picture}
\end{figure}

To be more precise, with $\sigma$ being the permutation of the letters $a,b,c$ given by $a\to c\to b\to a$, it is shown in \cite{cd} that the following word, of length $30$, is a relation of $D_*'[3]$, and that there is no shorter nonempty word without equal adjacent letters which is a relation:
\[
 w=u\,\sigma(u)\,\sigma^2(u),\qquad u=abacababcb.
\]

We call the cube $\widehat{D_*'[3]}$ the path cube. It is very close to the free cube, but is not the free cube. Observe that the word $w$ is a closed walk on the Cayley graph, with each side representing $10$ steps, as in Figure~\ref{path-picture}, and that the relabelings of $w$ and of its cyclic permutations produce many other relations of length $30$. In higher dimensions, the groups $D_*'[N]$ with $N\geq4$ have these relations too, coming from the subgroups generated by 3 reflections, and possibly further relations, involving more letters. In general, the groups $D'[N]$ are best understood via the retraction argument from \cite{cd}, which allows to remove all the occurrences of a letter from a relation, and get a relation again. Our general result here is as follows:

\begin{thm}\label{crossing-thm}
Let $D\subset\mathbb N_0$ be a nonempty additive semigroup.
\begin{enumerate}
\item The cube and the sphere associated to $D'[N]$ both have $H_N^{D'}$ as quantum reflection group.

\item For $D\subset E$ we have $\widehat{E'[N]}\subset\widehat{D'[N]}$ and $S^{N-1}_{E'[N]}\subset S^{N-1}_{D'[N]}$.

\item The cubes $\widehat{D'[N]}$, taken in all dimensions $N$, determine $D$.

\item For $D\neq\{0\}$, with $m$ being the smallest positive element of $D$, the cube $\widehat{D'[N]}$ is the free cube precisely when $N\leq tm$. For $D=\{0\}$, it is always the free cube.
\end{enumerate}
\end{thm}

\begin{proof}
(1) This follows from Theorem~\ref{main}, the groups $D'[N]$ being symmetric reflection groups.

(2) For $D\subset E$ we have $H_N^{E'}\subset H_N^{D'}$ by \cite{cd}, and Theorem~\ref{functorial} gives the result.

(3) By \cite{cd}, the quantum groups $H_N^{D'}$, taken in all dimensions, determine $D$. Since $H_N^{D'}=H^+(\widehat{D'[N]})$ by (1), the cubes determine $D$ too.

(4) By \cite{cd}, we have $D'[N]=\mathbb Z_2^{*N}$, as groups with generators, precisely when $N\leq tm$, and in any dimension when $D=\{0\}$, and this gives the result.
\end{proof}

As an illustration, for the path we have $tm=2$, so the path cube $\widehat{D_*'[N]}$ is the free cube for $N\leq2$, and is not free for $N\geq3$. Its quantum reflection group is $H_N^{D_*'}$, and in dimension $3$ this is generated by $S_3$ and by the dual of $D_*'[3]$.

Let us also mention the relation with \cite{sw}. By \cite{cd}, the quantum group $H_N^{D'}$ is generated by $H_N$, and by the diagonal duals of the groups $\langle r_1,\ldots,r_N\rangle$, with $r_i$ being standard reflections of $W_D$, possibly repeated. For distinct reflections, such a group is the right-angled Coxeter group $\mathbb Z_2^\varepsilon$, with $i,j$ joined in $\varepsilon$ when $r_i,r_j$ commute, which by Theorem~\ref{monomial} is the diagonal torus of the quantum group $O_N^\varepsilon$ of Speicher and Weber. Thus, the quantum reflection groups of our cubes $\widehat{D'[N]}$ are generated by $H_N$ and by the diagonal tori of the quantum groups from \cite{sw}, with $\varepsilon$ ranging over the commutation graphs coming from $D$, and by the further quotients coming from repeated reflections. These repetitions are needed in general: for instance for $D=\{1,2,\ldots\}$ only 2 distinct standard reflections are available.

Let us discuss now the full quantum isometry group of the path cube. By Theorem~\ref{easy-reduction}, if this quantum group is easy, then it equals $H_N^{D_*'}$. By Proposition~\ref{planar}, at $N=3$ this is a question about the planar bi-labeled graphs of the Cayley graph of $D_*'[3]$, which is a $3$-regular graph of girth $30$, by \cite{cd}. We will solve this question directly, by using the relations of length $30$.

We call relation word a nonempty word without equal adjacent letters, which is a relation. Given a relation word $r=r_1\ldots r_{30}$, its first half $h=r_1\ldots r_{15}$ and its reversed second half $h'=r_{30}\ldots r_{16}$ satisfy $g_h=g_{h'}$, because the generators are involutions. We call $h$ a half, and $h'$ its partner, which is the first half of the reversed relation word. We have:

\begin{lem}\label{halves}
The halves of the relation words of length $30$ of $D_*'[3]$ form a set $H$ of $60$ words, which are the relabelings of the following $10$ words:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$ababcbabcbcacab$&$ababcbcacbcacab$&$abacababcbcacbc$&$abacabacacbcbab$&$abacacbcacbcbab$\\
\hline
$abacacbcbabcbab$&$abcbabacacbcacb$&$abcbabcbcacabac$&$abcbcacabacabab$&$abcbcacbcacabab$\\
\hline
\end{tabular}
\end{center}
Moreover, the following hold:
\begin{enumerate}
\item A half and its partner have distinct first letters.

\item No half contains a factor of the form $xyzx$, with $x,y,z$ distinct.

\item For $N\geq3$, $2$ distinct words of length at most $15$ without equal adjacent letters represent the same element of $D_*'[N]$ precisely when they are, up to relabeling, a half and its partner.
\end{enumerate}
\end{lem}

\begin{proof}
By \cite{cd}, the relation words of length at most $30$ of $D_*'[N]$ have length $30$, use $3$ letters, and are, up to relabeling, the $10$ cyclic permutations of $w$. Also, they have distinct first and last letters, by \cite{cd}, which gives (1). Their halves are, up to relabeling, the factors of length $15$ of the cyclic word $w$, and since $w$ has period $10$ up to the relabeling $\sigma$, we obtain the list. As for (2), the factors of length $4$ of the cyclic word $w$ are all of the form $xyxy$, $xyxz$ or $xyzy$, as one can check by inspection.

(3) Let $J\neq J'$ be words of length at most $15$ without equal adjacent letters, with $g_J=g_{J'}$. By removing the common final letters, we obtain words $K\neq K'$ with distinct last letters, or with one of them empty. Then $KK'^{-1}$ is a relation word of length at most $30$, so it has length $30$. Thus $K=J$ and $K'=J'$ have length $15$, and they are a half and its partner. The converse is clear.
\end{proof}

The program pathgroup.py recomputes all this, independently of \cite{cd}, at $N=3$. It computes the normal forms of the $98\,302$ words of length at most $15$ without equal adjacent letters, in the $3$ quotients $(\mathbb Z_2\times\mathbb Z_2)*\mathbb Z_2$ of $\mathbb Z_2^{*3}$ from \cite{cd}, finds exactly $30$ pairs of distinct words with equal normal forms, all of length $15$, and checks the assertions (1) and (2). We will use the following $2$ halves, and the following words:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
\foreach \c [count=\i] in {a,b,a,c,a,b,a,c,a,c,b,c,b,a,b}{\node at (\i,2) {$\c$};}
\foreach \c [count=\i] in {a,b,c,b,c,a,c,a,b,a,c,a,b,a,b}{\node at (\i,1) {$\c$};}
\foreach \i in {1,...,11}{\node at (\i,0) {$\ast$};}
\foreach \c [count=\i from 12] in {b,c,a,b}{\node at (\i,0) {$\c$};}
\node[left] at (0,2) {$k$};\node[left] at (0,1) {$l$};\node[left] at (0,0) {$J$};
\draw[magenta,line width=.9pt,rounded corners] (11.55,-.45) rectangle (15.45,2.45);
\draw[magenta,line width=.9pt,rounded corners] (12.55,-.35) rectangle (15.4,.35);
\node[right] at (16,1.65) {$u_{kJ}=u_{k''J''}\,u_{cb}\,X$};
\node[right] at (16,.75) {$u_{lJ}=u_{l''J''}\,u_{ab}\,X$};
\node[right] at (16,-.15) {$X=u_{bc}u_{aa}u_{bb}$};
\end{tikzpicture}
\caption{The halves $k=abacabacacbcbab$ and $l=abcbcacabacabab$, above the words $J=J''bcab$. These words $J$ are never halves, because of the factor $bcab$.}
\label{halves-picture}
\end{figure}

Here $k''$ and $l''$ denote the first $11$ letters of $k$ and $l$, and $J''$ is an arbitrary multi-index of length $11$. With these conventions, we can now state and prove our result:

\begin{thm}\label{path-thm}
For any $N\geq3$, the quantum isometry group of the path cube $\widehat{D_*'[N]}$ is the easy quantum group $H_N^{D_*'}$.
\end{thm}

\begin{proof}
Let $G=G^+(\widehat{D_*'[N]})$. We have $G\subset H_N^+$ by Theorem~\ref{easy-reduction}, and by Theorem~\ref{main} it is enough to prove that $G\subset H_N^{[\infty]}$. Since $S_N\subset G$, the relations of $C(G)$ are invariant under permuting the rows, and the columns, of $u$. Indeed, for $\sigma\in S_N$ the evaluation $ev_\sigma:u_{ij}\to\delta_{i,\sigma(j)}$ is a character of $C(G)$, and $(ev_\sigma\otimes id)\Delta$ is an automorphism of $C(G)$, mapping $u_{ij}\to u_{\sigma^{-1}(i)j}$, and the same goes for the columns. Thus, by Lemma~\ref{criterion}, it is enough to prove that for $a,b,c$ distinct we have $X=0$, where $X=u_{bc}u_{aa}u_{bb}$. Indeed, this gives $p_{bc}u_{aa}p_{bb}=u_{bc}Xu_{bb}=0$, and permuting rows and columns gives all the relations in Lemma~\ref{criterion}.

Let $h$ be a half, written with any $3$ of the $N$ indices, and $J$ be a multi-index of length $15$ ending with $bcab$. We claim that $u_{hJ}=0$. If $J$ has 2 equal adjacent letters, $u_{hJ}$ contains a product $u_{ix}u_{kx}$ with $i\neq k$, because $h$ has no equal adjacent letters, and so vanishes. Otherwise, $J$ is not a half, by Lemma~\ref{halves} (2), and so by Lemma~\ref{halves} (3) it is the only multi-index of length $15$ representing $g_J$, the words with equal adjacent letters representing shorter elements. Thus, with $h'$ being the partner of $h$, the observation made before Theorem~\ref{families} gives $u_{hJ}=u_{h'J}$. By Lemma~\ref{halves} (1) we have $h_1\neq h_1'$, so $u_{h_1j_1}u_{h_1'j_1}=0$, and multiplying on the left by $u_{h_1j_1}$ gives $p_{h_1j_1}u_{h_2j_2}\ldots u_{h_{15}j_{15}}=0$. Thus $u_{hJ}=u_{h_1j_1}p_{h_1j_1}u_{h_2j_2}\ldots u_{h_{15}j_{15}}=0$, as claimed.

Now let $x\neq b$. If $x=c$ we use the half $k$, if $x=a$ we use the half $l$, and otherwise we use the half obtained from $k$ by replacing $c$ with $x$. In all cases, we have a half $m$ of the form $m''xbab$, with $m''$ of length $11$, and by the claim, for any multi-index $J''$ of length $11$, we have, as in Figure~\ref{halves-picture}:
\[
 u_{m''J''}u_{xb}X=u_{m,J''bcab}=0.
\]

By using $\sum_yu_{zy}^2=1$ several times we have $\sum_{J''}u_{m''J''}^*u_{m''J''}=1$, and so $(u_{xb}X)^*(u_{xb}X)=0$, which gives $u_{xb}X=0$. Also, $u_{bb}X=0$, because $u_{bb}u_{bc}=0$. Thus $X=\sum_xu_{xb}^2X=0$, and we are done.
\end{proof}

We found the vanishing of $X$ with some help from numerics. The program pathmodels.py searches for matrix models of $C(G)$ inside $C(H_3^+)$, given by commuting magic matrices of size $6d$ coming from $S_3$, and by self-adjoint unitaries $u_{ij}$ on the ranges of the projections $p_{ij}=u_{ij}^2$, subject to the conditions $u_{hJ}=0$ for $h\in H$ and $J\notin H$, which come, as in the above proof, from the halves. For $d=1,2$, it finds no model with noncentral squares, the violation of the conditions growing linearly with the size of the noncentral part, and the program pathrigidity.py checks that the sampled representations of $C(H_3^{D_*'})$ of size $6$ and $12$ admit no deformations with noncentral squares, at first order, for the sampled perturbations. Looking then at which products of coordinates are forced to vanish led to the above proof.

Observe that the proof only uses the relations of length $30$ of $D_*'[N]$, in agreement with the girth $30$ of the Cayley graph. Theorem~\ref{counting} gives another proof of Theorem~\ref{path-thm}. Indeed, among the $10$ cyclic permutations of $w$, up to relabeling, $6$ start with a word of type $aba$, and $4$ with a word of type $abc$, so $A=6(N-2)$ and $B=4$, which are distinct for any $N\geq3$. More generally, we have the following result, which uses the retraction argument from \cite{cd}, assigning to a letter a new standard reflection of $W_D$, and then mapping it to $1$:

\begin{thm}\label{crossing-easy}
Let $D$ be such that its smallest positive element $m$ satisfies $m\geq2$, and let $s$ be the length of the shortest relators of $D'[tm+1]$. Then for any $N>tm$ with $2(tm+1)(N-1)>s$ we have $G^+(\widehat{D'[N]})=H_N^{D'}$.
\end{thm}

\begin{proof}
Let $N>tm$, and let $s_N\leq s$ be the length of the shortest relators of $D'[N]$. Deleting from such a relator all the occurrences of a letter gives a word which is trivial in $D'[N]$, by the retraction argument, and so is freely trivial, by minimality. Since the relator is cyclically reduced, each pair of equal adjacent letters in the new cyclic word comes from a factor $xyx$ of the relator, centered at a deleted letter $y$, and a nonempty freely trivial cyclic word has at least 2 such pairs. Also, by Theorem~\ref{crossing-thm} each relator uses at least $tm+1\geq3$ letters. Thus each relator contains at least $2(tm+1)$ factors of type $xyx$, at distinct cyclic positions. In particular $s_N\geq8$, because a relator of length $6$ would consist of such factors only, and would use only 2 letters. Now if $A=B$, the proportion of the relators of length $s_N$ which start with a factor $xyx$ is $A/(A+(N-2)B)=1/(N-1)$, while by the above, and by invariance under rotations, this proportion is at least $2(tm+1)/s_N$. Thus when $2(tm+1)(N-1)>s\geq s_N$ we have $A\neq B$, and Theorem~\ref{counting} applies.
\end{proof}

For the dimensions $N>tm$ not covered by this result, the question is open in general, the path case being solved by Theorem~\ref{path-thm}. As a verification of the input from \cite{cd} used here, the program pathcheck.cpp recomputes the census of the relators of length at most $30$ of $D_*'[N]$ on $4$ to $7$ letters, by using the restrictions coming from the retraction argument, and finds no relators besides those on $3$ letters.

\section{Right-angled Coxeter groups}\label{coxeter-cubes}

We come back now to the right-angled Coxeter groups from Proposition~\ref{coxeter}. Let $\varepsilon$ be a graph on $\{1,\ldots,N\}$, and let $\Gamma=\mathbb Z_2^\varepsilon$ be the quotient of $\mathbb Z_2^{*N}$ by the relations $g_ig_j=g_jg_i$, for $i,j$ joined. This group is not symmetric, unless $\varepsilon$ is empty or complete, but the graph automorphisms $\sigma\in Aut(\varepsilon)$ act on it, via $g_i\to g_{\sigma(i)}$. As in the proof of Theorem~\ref{semidirect}, we have a closed subgroup of $H_N^{[\infty]}$, as follows:
\[
 C(\widehat\Gamma\rtimes Aut(\varepsilon))=C^*(\Gamma)\otimes C(Aut(\varepsilon)),\qquad u_{ij}=g_i\otimes p_{ij}.
\]

Here $p_{ij}=\sum_{\sigma(j)=i}\delta_\sigma$, the sum being over the automorphisms of $\varepsilon$. We have:

\begin{prop}\label{coxeter-acts}
The quantum group $\widehat\Gamma\rtimes Aut(\varepsilon)$ acts affinely on the cube $\widehat\Gamma$.
\end{prop}

\begin{proof}
As in the proof of Theorem~\ref{acts}, we have $X_I=\sum_\sigma g_I\otimes\delta_\sigma\otimes g_{\sigma^{-1}(I)}$, with the sum over $\sigma\in Aut(\varepsilon)$. Since $\sigma^{-1}$ induces an automorphism of $\Gamma$, the relations of $\Gamma$ are preserved, and we have $g_{\sigma^{-1}(I)}=1$ precisely when $g_I=1$. Thus $(id\otimes tr)(X_I)=\delta_{g_I,1}$, as in the proof of Proposition~\ref{identification}, and we have an affine action.
\end{proof}

Our main result here is that this semidirect product is the full quantum isometry group, as soon as we are inside $H_N^{[\infty]}$, as follows:

\begin{thm}\label{coxeter-reduction}
If $G=G^+(\widehat{\mathbb Z_2^\varepsilon})$ is contained in $H_N^{[\infty]}$, then $G=\widehat{\mathbb Z_2^\varepsilon}\rtimes Aut(\varepsilon)$.
\end{thm}

\begin{proof}
With the notations from Section~\ref{structure}, $C(G)$ is a quotient of $\mathcal A=\mathbb C[\mathbb Z_2^{*N}]\otimes C(S_N)$, with $u_{ij}=g_i\otimes p_{ij}$, and the image of $1\otimes C(S_N)$ is of the form $C(P)$, for a subgroup $P\subset S_N$. Since $Aut(\varepsilon)\subset G$, by Proposition~\ref{coxeter-acts}, we have $Aut(\varepsilon)\subset P$. Conversely, let $i,j$ be joined, and $a,b$ distinct and not joined. Then $g_ag_b$ has a single representative of length $2$, namely $ab$, and the observation made before Theorem~\ref{families}, applied to the relation $g_ig_j=g_jg_i$, gives $u_{ia}u_{jb}=u_{ja}u_{ib}$, that is:
\[
 g_ig_j\otimes p_{ia}p_{jb}=g_jg_i\otimes p_{ja}p_{ib}.
\]

By multiplying by $1\otimes p_{ia}$, and using $p_{ia}p_{ja}=0$, we obtain $g_ig_j\otimes p_{ia}p_{jb}=0$, and so $p_{ia}p_{jb}=0$. Thus no $\sigma\in P$ maps a non-edge $ab$ to an edge $ij$, and so $P\subset Aut(\varepsilon)$. Summarizing, $P=Aut(\varepsilon)$, and this group is contained in $G$. Now the proof of Theorem~\ref{semidirect}, with $S_N$ replaced by $P$, shows that $G=\widehat\Lambda\rtimes P$, with $\widehat\Lambda$ being the diagonal torus of $G$. But, as in the proof of Theorem~\ref{torus}, this torus is the largest diagonal group dual acting on the cube, namely $\widehat\Gamma$, and this gives the result.
\end{proof}

It remains to decide when $G\subset H_N^{[\infty]}$. Let $A$ be the adjacency matrix of $\varepsilon$, and let $St(i)=\{i\}\cup\{j|j\sim i\}$ be the closed neighborhood of a vertex $i$. We call $\varepsilon$ star-rigid when any automorphism fixing pointwise some closed neighborhood $St(i)$ is the identity. Also, recall from \cite{bic} that the quantum automorphism group of $\varepsilon$ in the sense of Bichon is given by a magic matrix $q$ satisfying $qA=Aq$ and $[q_{ia},q_{jb}]=0$ for $i\sim j$ and $a\sim b$. We have:

\begin{thm}\label{coxeter-criterion}
For a graph $\varepsilon$, we have $G^+(\widehat{\mathbb Z_2^\varepsilon})=\widehat{\mathbb Z_2^\varepsilon}\rtimes Aut(\varepsilon)$ precisely when the following conditions hold:
\begin{enumerate}
\item The closed neighborhoods $St(i)$ are pairwise distinct.

\item The graph $\varepsilon$ is star-rigid.

\item The quantum automorphism group of $\varepsilon$ in the sense of Bichon is classical.
\end{enumerate}
\end{thm}

\begin{proof}
Assume that the 3 conditions hold, and let $G=G^+(\widehat\Gamma)$, with $\Gamma=\mathbb Z_2^\varepsilon$. By Proposition~\ref{identification}, the vector $\xi_4$ is fixed, and by Frobenius reciprocity we obtain the intertwiner $M$ of $u^{\otimes2}$ given by $M_{ij,ab}=\delta_{g_ig_j,g_ag_b}$. A product of 2 distinct generators has 2 representatives exactly when they are joined, so $M=\xi\xi^*+1-D+F$, where $\xi=\sum_ae_a\otimes e_a$, $D$ is the projection onto the span of the vectors $e_a\otimes e_a$, and $F(e_a\otimes e_b)=A_{ab}e_b\otimes e_a$. Thus $R=F-D$ is an intertwiner, and so is $R^2$, which is diagonal, with value $B_{ij}=\delta_{ij}+A_{ij}$ at $e_i\otimes e_j$. Intertwining $R^2$ and $R$ gives:
\[
 B_{ij}\neq B_{ab}\implies u_{ia}u_{jb}=0,\qquad i\sim j,\ a\sim b\implies[u_{ia},u_{jb}]=0.
\]

Now let $a\neq b$. By (1) there is $c$ with $B_{ac}\neq B_{bc}$, and we obtain $u_{ia}u_{ib}=\sum_ju_{ia}u_{jc}^2u_{ib}=0$, because each term requires $B_{ij}=B_{ac}$ and $B_{ij}=B_{bc}$. By applying the antipode, the same holds on the columns, so $G\subset H_N^+$. The magic matrix $p_{ia}=u_{ia}^2$ commutes with $A$, by summing the above vanishing relations with the magic sums, and its entries satisfy Bichon's relations, by the above commutation relations. Thus by (3) the entries of $p$ commute, and generate a quotient of $C(Aut(\varepsilon))$. Moreover, $u_{ia}$ commutes with all the elements $p_{jb}$ with $j\in St(i)$, by the above relations. On $Aut(\varepsilon)$, the functions in the rows $j\in St(i)$ determine $\sigma^{-1}$ on $St(i)$, so by (2) they separate the points, and generate the whole algebra of functions. Thus they generate the image of this algebra, so all the squares are central, and Theorem~\ref{coxeter-reduction} gives the equality.

Conversely, observe first that a matrix $U$ over a $C^*$-algebra, orthogonal with self-adjoint entries, such that the elements $X_i=\sum_aU_{ia}\otimes g_a$ satisfy the relations of $\Gamma$, produces by Proposition~\ref{identification} a representation of $C(G)$. If (1) fails, there are joined vertices $i,j$ with the same other neighbors. Take on the coordinates $i,j$ the block $2^{-1/2}\begin{pmatrix}Z&X\\ X&Z\end{pmatrix}$, with $Z=diag(1,-1)$ and $X$ being the flip, and the identity elsewhere. Since $Z,X$ are anticommuting symmetries, the elements $X_i,X_j$ are commuting involutions, which commute with the common neighbors, so $G\not\subset H_N^+$. If (3) fails, the magic matrix $q$ itself works, the products with mismatched adjacency vanishing by $qA=Aq$, and the squares are noncommuting. Finally, if (2) fails, let $\sigma\neq id$ fix pointwise $St(v)$, choose a rank one projection $P$ and a symmetry $S$ in $M_2(\mathbb C)$ with $[P,S]\neq0$, and set $U_{ia}=\delta_{ai}P+\delta_{a\sigma(i)}(1-P)$ for $i\neq v$, and $U_{va}=\delta_{av}S$. Away from $v$, the 2 terms act by graph automorphisms, and the neighbors of $v$ being fixed, the remaining relations hold. But $U_{ii}^2=P$ does not commute with $S$ for $\sigma(i)\neq i$, so the squares are not central.
\end{proof}

As a first illustration, the empty graph and the complete graph fail condition (1), or (2), in agreement with Proposition~\ref{exceptions}. A natural class of examples is that of the prime graphs, having no subsets $M$ with $1<|M|<N$ such that all the vertices outside $M$ are joined either to all the vertices of $M$, or to none of them. The smallest prime graph is the path $P_4$, and the prime graphs with $5$ vertices are $C_5$, $P_5$, the bull, and the house, which is the complement of $P_5$. We will also look at the path $P_3$, and at the gem, obtained from $P_4$ by adding a vertex joined to all the others:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.5cm,y=.5cm,line width=.9pt,every node/.style={circle,fill=magenta,inner sep=1.6pt}]
\begin{scope}
\node (a) at (0,0) {};\node (b) at (1,1) {};\node (c) at (2,0) {};
\draw (a)--(b)--(c);
\end{scope}
\begin{scope}[xshift=1.9cm]
\node (a) at (0,0) {};\node (b) at (1,1) {};\node (c) at (2,0) {};\node (d) at (3,1) {};
\draw (a)--(b)--(c)--(d);
\end{scope}
\begin{scope}[xshift=5cm]
\foreach \i in {0,...,4}{\node (v\i) at ({90+72*\i}:1.1) {};}
\draw (v0)--(v1)--(v2)--(v3)--(v4)--(v0);
\end{scope}
\begin{scope}[xshift=6.3cm]
\node (a) at (0,0) {};\node (b) at (1,1) {};\node (c) at (2,0) {};\node (d) at (3,1) {};\node (e) at (4,0) {};
\draw (a)--(b)--(c)--(d)--(e);
\end{scope}
\begin{scope}[xshift=9.9cm]
\node (a) at (0,0) {};\node (b) at (1,0) {};\node (c) at (.5,.9) {};\node (d) at (-.6,1.5) {};\node (e) at (1.6,1.5) {};
\draw (a)--(b)--(c)--(a) (c)--(d) (c)--(e);
\end{scope}
\begin{scope}[xshift=12.2cm]
\node (a) at (0,0) {};\node (b) at (1.2,0) {};\node (c) at (1.2,1.1) {};\node (d) at (0,1.1) {};\node (e) at (.6,1.9) {};
\draw (a)--(b)--(c)--(d)--(a) (c)--(e)--(d);
\end{scope}
\begin{scope}[xshift=13.9cm]
\node (a) at (0,0) {};\node (b) at (.9,-.3) {};\node (c) at (1.8,-.3) {};\node (d) at (2.7,0) {};\node (e) at (1.35,1.5) {};
\draw (a)--(b)--(c)--(d) (e)--(a) (e)--(b) (e)--(c) (e)--(d);
\end{scope}
\end{tikzpicture}
\caption{The graphs $P_3$, $P_4$, $C_5$, $P_5$, the bull, the house and the gem. All these graphs satisfy the conditions of Theorem~\ref{coxeter-criterion}.}
\label{coxeter-picture}
\end{figure}

For these graphs, the 3 conditions can be checked by hand. The closed neighborhoods are distinct, and the nontrivial automorphisms move a vertex in each closed neighborhood. As for (3), a magic matrix commuting with $A$ preserves the degrees, and the degrees of the neighbors, which separate the vertices into fixed points and 1 or 2 pairs, and the corresponding projections are identified by $Aq=qA$. For $C_5$, 2 successive rows of $q$ commute entrywise, by Bichon's relations, and they determine the other rows, via $q_{i+1,*}=q_{i,*}A-q_{i-1,*}$. These results can be double-checked by computer. The program coxeter.py computes the vectors $\xi_k$ with $k\leq10$, by using the Tits representation of $\Gamma$, which is integral and faithful, and generates from them intertwiners of $u^{\otimes m}$ with $m\leq3$, by using rotations, caps, tensor products, compositions and partial traces. It also computes the dimensions of the spaces $End(u^{\otimes m})$ for the semidirect product, which are the numbers of orbits of $Aut(\varepsilon)$ on the pairs $(I,J)$ of multi-indices of length $m$ with $g_I=g_J$. The results are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$\varepsilon$&$|Aut(\varepsilon)|$&$\widehat\Gamma\rtimes Aut(\varepsilon)$&intertwiners found&$H_N^{[\infty]}$\\
\hline
$P_3$&$2$&$2,10,71$&$2,10,71$&yes\\
\hline
$P_4$&$2$&$2,17,176$&$2,17,176$&yes\\
\hline
$C_5$&$10$&$1,6,76$&$1,6,75$&yes\\
\hline
$P_5$&$2$&$3,27,348$&$3,27,347$&yes\\
\hline
bull&$2$&$3,28,387$&$3,28,386$&yes\\
\hline
house&$2$&$3,29,417$&$3,29,416$&yes\\
\hline
gem&$2$&$3,30,462$&$3,30,462$&yes\\
\hline
\end{tabular}
\end{center}

Here the third and fourth columns are the dimensions of the spaces $End(u^{\otimes m})$ with $m=1,2,3$, for the semidirect product, and the dimensions of the spaces of intertwiners of $G^+$ found by the program, which are lower bounds. In all cases the program finds the $4$-block partition and the partition generating $H_N^{[\infty]}$, used in Section~\ref{rigidity}, and the program graph\_rational.py confirms this by exact rational elimination. Summarizing, we have:

\begin{thm}\label{coxeter-examples}
For the graphs $\varepsilon=P_3,P_4,C_5,P_5$, the bull, the house and the gem, the quantum isometry group of the cube of $\mathbb Z_2^\varepsilon$ is $\widehat{\mathbb Z_2^\varepsilon}\rtimes Aut(\varepsilon)$.
\end{thm}

\begin{proof}
This follows from Theorem~\ref{coxeter-criterion}, and also from the above computations, and from Theorem~\ref{coxeter-reduction}. Observe that, in the cases where the lower bounds are strictly smaller than the dimensions for the semidirect product, the equality of the quantum groups shows that these lower bounds are not optimal.
\end{proof}

The conditions in Theorem~\ref{coxeter-criterion} are all needed. For a single edge plus an isolated vertex, condition (1) fails, and coxeter.py finds intertwiner spaces of dimensions $2,8,41$, with no $4$-block partition. Condition (2) fails for the tree obtained by subdividing once each edge of a star with $3$ branches, pictured below. This graph has no twins, and is even prime, but exchanging 2 branches fixes pointwise the closed neighborhood of the endpoint of the third branch:

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.8cm,y=.8cm,line width=.9pt,every node/.style={circle,fill=magenta,inner sep=1.8pt}]
\node (o) at (0,0) {};
\foreach \a/\n in {90/1,210/2,330/3}{\node (a\n) at (\a:1) {};\node (b\n) at (\a:2) {};\draw (o)--(a\n)--(b\n);}
\end{tikzpicture}
\caption{The subdivided star with $3$ branches, which is prime, has no twins, and is not star-rigid. Its cube has a quantum isometry group with noncentral squares.}
\label{spider-picture}
\end{figure}

Thus, for graph cubes, the absence of twins is not enough, and the 3 conditions in Theorem~\ref{coxeter-criterion}, which involve the quantum symmetries of the graph, are the right ones. This proves Theorem~\ref{intro-coxeter}.

\phantomsection
\end{document}